\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\usepackage[expansion=false]{microtype}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\hh}{\widehat h}
\newcommand{\lmax}{\lambda_{\max}}
\newcommand{\lmin}{\lambda_{\min}}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\lc}{lc}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}

\title{A linear-in-rank bound for integral arithmetic progressions\\ on elliptic curves}
\author{Jake Crim}
\date{October 2026}

\begin{document}
\maketitle

\begin{abstract}
Every known bound on the length $N$ of an $x$-progression on an elliptic curve of rank $r$ has the
shape $N\le C^{1+r}$. We prove a bound that is linear in the rank for \emph{integral}
progressions, with an error depending only on the height of the model. Let $y^2=x^3+a_2x^2+a_4x+a_6$
be an integral model and $H_f=1+|a_2|+|a_4|+|a_6|$. For every $\varepsilon>0$, every integral
$x$-progression of length $N$ satisfies
\[
N\le\bigl(\tfrac32+\varepsilon\bigr)s+C_\varepsilon\sqrt{1+\log H_f},
\]
where $s\le r$ is the rank of the span of the progression. In particular
$N\le(\tfrac32+o(1))s$ whenever $\log H_f=o(N^2)$.

The proof has two halves.
\begin{itemize}
\item The \emph{local theory} consists of exact point counts, the root-class lemma, pinned values, and a
forbidden range of primes reaching $N^2/49$ by a shift-and-square argument. It forces
$\log|b|\gg N^2$, where $b$ is the common difference.
\item The \emph{spectral cap} is proved in an exact form. Splitting the Néron--Tate pairing into local
kernels of positive type and summing the regularised diagonal terms over all places gives an
identity in which the bad-prime corrections cancel. Combined with a uniform archimedean separation
lemma, this yields
$\lmax(G)\le\tfrac34\log X+\tfrac14\psi(N-1)+\tfrac54\log H_f+2$, where $X=\max|x_i|$.
\end{itemize}

Over function fields we prove an exact colouring formula for the Gram matrix of a progression of
integral sections, which gives $N\le\min(6\chi,\tfrac32 s)$. We also classify the $3$-term Gram types
on rational elliptic surfaces and show that all of them occur, and we show that all sign data
are realised on elliptic $K3$ surfaces. The main bound is vacuous for every known example (all have
$N\le14$); its interest is that it is linear rather than exponential in the rank.
\end{abstract}



\tableofcontents

\section{Introduction}\label{sec:intro}

Let $E/\Q$ be an elliptic curve given by a Weierstrass equation. An \emph{$x$-progression} of length
$N$ is a sequence of points $P_0,\dots,P_{N-1}\in E(\Q)$ whose $x$-coordinates form a non-constant
arithmetic progression. Bremner \cite{Bremner} observed that such points tend to be independent in
the Mordell--Weil group, and conjectured that long progressions force large rank. This was motivated in
part by \cite{BST}, where it is shown that the curves $y^2=x(x^2-n^2)$ of rank one have no non-trivial
integral progressions. Garcia-Fritz and
Pasten \cite{GFP19} proved this for families with fixed $j$-invariant, in the form
$1+r\ge c(j_0)\log N$. Combined with the uniform Mordell--Lang theorem of Gao--Ge--Kühne \cite{GGK},
their method gives $N\le c^{1+r}$ \cite{GFP26b}; Harrison, Mudgal and Schmidt \cite{HMS} give another
proof with an effective absolute constant. All of these bounds are exponential in the rank.

In this paper we prove a bound that is \emph{linear} in the rank for \emph{integral} progressions,
at the cost of a mild dependence on the height of the model. Write the model as
\begin{equation}\label{eq:Wintro}
y^2=x^3+a_2x^2+a_4x+a_6,\qquad a_k\in\Z,\qquad H_f=1+|a_2|+|a_4|+|a_6|,
\end{equation}
and let $s$ be the rank of the subgroup generated by the progression, so $s\le r=\rank E(\Q)$.

\begin{theorem}\label{thm:main}
For every $\varepsilon>0$ there is an effective constant $C_\varepsilon$ such that every integral
$x$-progression of length $N$ on~\eqref{eq:Wintro} satisfies
\[
N\le\bigl(\tfrac32+\varepsilon\bigr)s+C_\varepsilon\sqrt{1+\log H_f}.
\]
In particular $N\le(\tfrac32+o(1))s$ along any sequence of progressions with $\log H_f=o(N^2)$.
\end{theorem}

The result also holds for every integral cubic model (Remark~\ref{rem:models}). It is
Corollaries~\ref{cor:32} and~\ref{cor:general} below. The proof has two halves.

\emph{Local theory} (Sections~\ref{sec:local}--\ref{sec:denominator}). A progression of length $N$
reduces to too many points modulo small good primes. Combining exact point counts with a root-class
lemma and Hasse's bound, and then a shift-and-square argument based on Weil's bound, we show that every
prime $5\le p\le((N-77)/7)^2$ divides $2b\,\lc(f)\disc(f)$ (Theorem~\ref{thm:forbidden}). Hence
$\log|b|\gg N^2$, so the points of a long progression have large height.

\emph{Spectral cap} (Sections~\ref{sec:trace}--\ref{sec:kernels}). Let $G$ be the Gram matrix of the
Néron--Tate pairing on the progression. Since $\rank G=s$, the trace inequality
$\tr G\le s\,\lmax(G)$ bounds $N$ as soon as $\lmax(G)$ is controlled. We split the pairing into
local kernels of positive type, using an antisymmetrised positivity lemma
(Lemma~\ref{lem:posdef}), and prove an exact identity for the regularised diagonal in which all
bad-prime corrections cancel (Theorem~\ref{thm:exact}). With a uniform archimedean separation lemma
this gives
\[
\lmax(G)\le\tfrac34\log X+\tfrac14\psi(N-1)+\tfrac54\log H_f+2,\qquad X=\max_i|x_i|
\]
(Theorem~\ref{thm:cap}). Comparing with $\tr G\approx\tfrac12N\log X$ gives Theorem~\ref{thm:main}.

\emph{Function fields} (Section~\ref{sec:ff}). Over $\C(t)$ the corresponding statements are exact:
the Gram matrix of a progression of integral sections is determined by sign data at the zeros of the
common difference (Theorem~\ref{thm:ff}). We classify the $3$-term types on rational elliptic
surfaces and realise all sign data on elliptic $K3$ surfaces (Theorems~\ref{thm:types}
and~\ref{thm:k3}).

Section~\ref{sec:prior} discusses the relation of the method to earlier work of Baker--Petsche,
Hindry--Silverman and Helfgott--Venkatesh. Section~\ref{sec:GFP} compares the consequences with those
of \cite{GFP19}, and Section~\ref{sec:status} lists open problems. Statements marked
\emph{computer-assisted} rely on computations described in Appendix~\ref{app:comp}.

\subsection*{Conventions}
\begin{itemize}[leftmargin=*]
\item $h(x)=\log\max(|u|,|v|)$ for $x=u/v$ in lowest terms.
\item $\hh$ is the canonical height in Silverman's normalisation, so $\hh\approx\tfrac12h(x)$.
\item Our pairing is $\langle P,Q\rangle=\tfrac14\bigl(\hh(P+Q)-\hh(P-Q)\bigr)$, so
$\langle P,P\rangle=\hh(P)$. For points $P_i$ we write $G_{ij}=\langle P_i,P_j\rangle$ and
$\hh_i=\hh(P_i)$.
\item The \emph{span rank} $s$ is the rank of the subgroup generated by the $P_i$; it equals
$\rank G$.
\item $\psi(n)=\log\operatorname{lcm}(1,\dots,n)=\sum_p m_p(n)\log p$, with
$m_p(n)=\max_{1\le k\le n}v_p(k)$. Also $\vartheta(x)=\sum_{p\le x}\log p$.
\end{itemize}

\section{Setting}\label{sec:setting}

For the local theory (Sections~\ref{sec:local}--\ref{sec:denominator}) we work in an integral model
\begin{equation}\label{eq:model}
C:\ y^2=f(x),\qquad f\in\Z[x],\quad \deg f=m\in\{3,4\},\quad \disc f\neq0,
\end{equation}
with points $P_i=(x_i,y_i)$, $x_i=a+ib$ $(0\le i<N)$, $a,b\in\Z$, $b\ne0$, $y_i\in\Z$. Put
\[
S=\{p\ \text{prime}:\ p\mid 2b\,\lc(f)\disc(f)\}.
\]
A rational progression $x_k=(\alpha+k\beta)/s^2$ becomes integral in a rescaled model, so working
with integral progressions on integral models covers common-denominator progressions as well.

For the spectral half (Sections~\ref{sec:trace}--\ref{sec:linear}) we take a \emph{monic} cubic model
\begin{equation}\label{eq:W}
W:\ y^2=f(x)=x^3+a_2x^2+a_4x+a_6,\qquad a_k\in\Z,\qquad H_f:=1+|a_2|+|a_4|+|a_6|.
\end{equation}
Its discriminant is $\Delta_W=16\disc f$, and $\Delta_{\min}$ denotes the minimal discriminant of $E$.
We write $X=\max_i|x_i|$ and $L=\log X$.

\section{Point counts, root classes and pinned values}\label{sec:local}

Recall that $2\in S$, so every $p\notin S$ is odd, and $f\bmod p$ is a squarefree polynomial of degree
$m$ with unit leading coefficient. For $m=3$ the reduction of~\eqref{eq:model} is then an elliptic
curve $E_p/\F_p$ with exactly one point at infinity. We put $a_p=p+1-\#E_p(\F_p)$, so that
$|a_p|\le2\sqrt p$ by Hasse.

\begin{proposition}[Point counts]\label{prop:counts}
Let $p\notin S$, and let $z_p$ be the number of residues $x_i\bmod p$ at which $f\equiv0\pmod p$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\#C^{\mathrm{aff}}(\F_p)\ge 2(\min(N,p)-z_p)+z_p$.
\item If $p\le N$, then the residues $x_i\bmod p$ exhaust $\F_p$, and $z_p$ is the number of roots of
$f$ in $\F_p$. If moreover $m=3$, then $a_p=z_p-p$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $p\nmid b$, the residues $a+ib$ with $0\le i<\min(N,p)$ are pairwise distinct. At each such
residue $r$ we have $f(r)\equiv y_i^2$, a square. If $f(r)\not\equiv0$, then $(r,\pm y_i)$ are two
points; if $f(r)\equiv0$, there is one point. This gives~(a).

If $p\le N$, every $x\in\F_p$ is such a residue. Hence $\#C^{\mathrm{aff}}(\F_p)=2p-z_p$, with $z_p$
the number of roots of $f$ in $\F_p$. Adding the single point at infinity gives
$\#E_p(\F_p)=2p-z_p+1$, that is, $a_p=z_p-p$.
\end{proof}

\begin{lemma}[Root-class lemma]\label{lem:rootclass}
Let $p\nmid b\,\lc(f)\disc(f)$, and let $r\in\F_p$ be a root of $f\bmod p$. Then at most one index $i$
has $x_i\equiv r\pmod p$.
\end{lemma}

\begin{proof}
Since $p\nmid\lc(f)\disc(f)$, the root $r$ is simple, so $f'(r)\not\equiv0$. By Hensel's lemma there is
a unique $\tilde r\bmod p^2$ above $r$ with $f(\tilde r)\equiv0\pmod{p^2}$.

If $x_i\equiv r$, then $p\mid y_i$, so $p^2\mid f(x_i)$ and therefore $x_i\equiv\tilde r\pmod{p^2}$.

Now suppose two indices $i<i'$ satisfy $x_i\equiv x_{i'}\equiv r$. Then $i'\ge i+p$, so $i+p$ is also
an index, and $x_{i+p}\equiv r$. By the previous paragraph $x_i\equiv x_{i+p}\equiv\tilde r\pmod{p^2}$.
But $x_{i+p}-x_i=pb$ has $p$-adic valuation exactly $1$, a contradiction.
\end{proof}

\begin{corollary}\label{cor:zp}
If $p\notin S$ and $p\le N$, then $z_p\le\max(0,2p-N)$. Moreover the roots of $f\bmod p$ lie in the
residue classes $a+jb$ with $N-p\le j\le p-1$.
\end{corollary}

\begin{proof}
For $0\le j\le p-1$, the class $a+jb\bmod p$ contains the indices $i\equiv j\pmod p$ with $0\le i<N$.
There are $\lfloor (N-1-j)/p\rfloor+1\ge1$ of them, and the count is $1$ exactly when
$N-p\le j\le p-1$.

By Lemma~\ref{lem:rootclass}, every root class contains exactly one index. There are
$\max(0,2p-N)$ such classes.
\end{proof}

\begin{theorem}[Pinned values]\label{thm:pinned}
Let $m=3$, $p\notin S$ and $p\le N$. Then $a_p=z_p-p$, where $z_p\in\{0,1,3\}$ and
$z_p\le\max(0,2p-N)$. Moreover:
\begin{enumerate}[label=\textup{(\alph*)}]
\item No prime $p\ge11$ with $p\le N$ lies outside $S$.
\item The possible values for $p=3,5,7$ are as follows.
\begin{center}
\begin{tabular}{cccc}
\toprule
$N$ & $a_3$ & $a_5$ & $a_7$\\
\midrule
$3$ & $-3,-2,0$ & -- & --\\
$4$--$5$ & $-3,-2$ & $-4,-2$ $(N=5)$ & --\\
$6$--$7$ & $-3$ & $-4,-2$ & $-4$ $(N=7)$\\
$8$--$9$ & $-3$ & $-4$ & $-4$\\
$10$--$11$ & $-3$ & $5\in S$ & $-4$\\
$\ge12$ & $-3$ & $5\in S$ & $7\in S$\\
\bottomrule
\end{tabular}
\end{center}
\end{enumerate}
In particular, for $N\ge12$ every prime $p\le N$ other than $3$ lies in $S$, and $a_3=-3$ if
$3\notin S$.
\end{theorem}

\begin{proof}
A squarefree cubic over $\F_p$ has $0$, $1$ or $3$ roots in $\F_p$: if two roots are rational, so is the
third. With Proposition~\ref{prop:counts}(b) and Corollary~\ref{cor:zp}, this gives $a_p=z_p-p$ with
$z_p\in\{0,1,3\}$ and $z_p\le\max(0,2p-N)$. It remains to intersect with the Hasse bound
$|z_p-p|\le2\sqrt p$.
\begin{itemize}
\item \emph{$p\ge11$.} Hasse would need $z_p\ge p-2\sqrt p\ge 11-2\sqrt{11}>4$, which is impossible.
\item \emph{$p=7$.} Hasse forces $z_7\ge 7-2\sqrt7>1.7$, so $z_7=3$ and $a_7=-4$. The constraint
$3\le 14-N$ requires $N\le11$.
\item \emph{$p=5$.} Hasse forces $z_5\ge1$, so $z_5\in\{1,3\}$ and $a_5\in\{-4,-2\}$. The constraint
$z_5\le10-N$ excludes $z_5=3$ for $N\ge8$ and excludes everything for $N\ge10$.
\item \emph{$p=3$.} Every $z_3\in\{0,1,3\}$ is allowed by Hasse. The constraint $z_3\le 6-N$ leaves
$\{0,1,3\}$ for $N=3$, $\{0,1\}$ for $N=4,5$, and $\{0\}$ for $N\ge6$.
\end{itemize}
\end{proof}

\section{The forbidden range}\label{sec:forbidden}

We use Weil's bound in the following form \cite[Thm.~11.23]{IK}, \cite[Thm.~2C$'$]{Schmidt},
\cite[Thm.~5.41]{LN}. The hypothesis in \cite{IK} reads ``$f$ is not a $d$-th power''. It has to be
understood over $\overline{\F}_p$: for a nonsquare $c\in\F_p^\times$ the constant $f=c$ is not a square
in $\F_p[X]$, yet $\bigl|\sum_x\chi(c)\bigr|=p$.

\begin{lemma}[Weil]\label{lem:weil}
Let $p$ be odd and let $\chi$ be the quadratic character of $\F_p$. Let $G\in\F_p[X]$ be a polynomial that
is not a constant multiple of a square, with $d$ distinct roots in $\overline{\F}_p$. Then
$\bigl|\sum_{x\in\F_p}\chi(G(x))\bigr|\le(d-1)\sqrt p$.
\end{lemma}

\begin{lemma}[Shift and square]\label{lem:shift}
Let $p>m$, $p\notin S$ and $N\le p$. Then for every integer $H$ with $m+1\le H<N$,
\begin{equation}\label{eq:shift}
(N-H)(H-m)^2\ \le\ Hp+(2m-1)H(H-1)\sqrt p .
\end{equation}
\end{lemma}

\begin{proof}
Put $g(t)=f(a+bt)\in\F_p[t]$. Since $p\nmid b\,\lc(f)\disc(f)$, $g$ is squarefree of degree $m$. Write
$R\subset\overline{\F}_p$ for its root set, so $|R|=m$. For $x\in\F_p$ let
\[
T(x)=\sum_{h=1}^{H}\chi\bigl(g(x+h)\bigr).
\]

\emph{Lower bound.} Take $x\in\{-1,0,\dots,N-H-1\}$. Then $x+h\in[0,N-1]$ for $1\le h\le H$, so
$g(x+h)\equiv y_{x+h}^2$ and $\chi(g(x+h))\in\{0,1\}$. The values vanish only at roots of $g$, and
there are at most $m$ such $h$ (since $H<p$, the $x+h$ are distinct mod $p$). Hence $T(x)\ge H-m$.
These $N-H$ values of $x$ are distinct mod $p$, since $N\le p$. Therefore
\[
\sum_{x\in\F_p}T(x)^2\ \ge\ (N-H)(H-m)^2.
\]

\emph{Upper bound.} Expanding,
\[
\sum_{x\in\F_p}T(x)^2=\sum_{h_1,h_2=1}^H\ \sum_{x}\chi\bigl(g(x+h_1)g(x+h_2)\bigr).
\]
The $H$ diagonal terms are each at most $p$.

For $h_1\ne h_2$, put $G(X)=g(X+h_1)g(X+h_2)$. It has at most $2m$ distinct roots. It is a constant
times a square only if every root is double, that is, only if $R-h_1=R-h_2$. That would make $R$
invariant under translation by $c=h_1-h_2\in\F_p^\times$. In characteristic $p$, the orbit of any
point under translation by $c$ has exactly $p$ elements, and $p>m=|R|$, so this is impossible.

Lemma~\ref{lem:weil} therefore bounds each of the $H(H-1)$ off-diagonal terms by $(2m-1)\sqrt p$.
\end{proof}

\begin{corollary}\label{cor:7sqrtp}
Let $p\notin S$ and $N\le p$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $N\le(2m+1)\sqrt p\,(1+o(1))$ as $p\to\infty$. For cubics this reads $N\le7\sqrt p(1+o(1))$.
\item If $m=3$ and $p\ge144$, then $N\le 7\sqrt p+77$.
\end{enumerate}
\end{corollary}

\begin{proof}
Put $u=\sqrt p$ and $H=\lfloor u\rfloor$. If $N\le H$ there is nothing to prove, so assume $H<N$.
Since $H\le u$, we have $H(H-1)\sqrt p\le H\cdot p$, and~\eqref{eq:shift} gives
\[
(N-H)(H-m)^2\le 2mHp,\qquad\text{so}\qquad N\le H+\frac{2mHp}{(H-m)^2}.
\]
This is $(2m+1)u(1+O(1/u))$, which proves~(a).

For~(b), take $m=3$ and $u\ge12$. The function $H\mapsto H/(H-3)^2$ is decreasing for $H>3$, and
$H\ge u-1$, so
\[
N\le u+\frac{6(u-1)u^2}{(u-4)^2}=7u+\frac{6u(7u-16)}{(u-4)^2}.
\]
The last term is decreasing in $u$ for $u>4$, and equals $76.5$ at $u=12$.
\end{proof}

\begin{theorem}[Forbidden range, cubic case]\label{thm:forbidden}
Let $m=3$ and $N\ge12$. Each prime $p$ in the following ranges lies in $S$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $5\le p\le N$;
\item $N<p$ with $p+2\sqrt p<2N-3$;
\item $\max(N,144)\le p<\bigl((N-77)/7\bigr)^2$.
\end{enumerate}
Consequently every prime $5\le p\le Y_N$ lies in $S$, where
\[
Y_N:=\max\Bigl(2N-2\sqrt{2N}-5,\ \bigl(\tfrac{N-77}{7}\bigr)^2\mathbf 1_{N\ge154}\Bigr).
\]
\end{theorem}

\begin{proof}
(i) is Theorem~\ref{thm:pinned}.

(ii) Suppose $p>N$ and $p\notin S$. Then the $N$ residues $x_i\bmod p$ are distinct, and $z_p\le3$.
Proposition~\ref{prop:counts}(a) and the affine form of Hasse's bound \cite[Thm.~11.25]{IK} give
$2N-z_p\le\#C^{\mathrm{aff}}(\F_p)\le p+2\sqrt p$.
So any prime with $p+2\sqrt p<2N-3$ must lie in $S$.

(iii) is the contrapositive of Corollary~\ref{cor:7sqrtp}(b).

For the consequence: if $p\le2N-2\sqrt{2N}-5$, then $p+2\sqrt p\le 2N-5<2N-3$. So the ranges (i)--(iii)
cover every prime in $[5,Y_N]$.
\end{proof}

\begin{corollary}[Height of the progression]\label{cor:height}
Let $m=3$ and $N\ge12$. Then
\[
\log|2b\,\lc(f)\disc(f)|\ \ge\ \vartheta(Y_N)-\log3 .
\]
In particular $\log|2b\,\lc(f)\disc(f)|\ge(1-o(1))N^2/49$. By \cite[(3.16)]{RS},
$\vartheta(x)\ge x(1-1/\log x)$ for $x\ge41$.
\end{corollary}

\begin{proof}
The primes in $S$ are distinct prime divisors of $2b\lc(f)\disc(f)$. By Theorem~\ref{thm:forbidden},
together with $2\in S$, they include every prime $p\le Y_N$ except possibly $3$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{rrrrr}
\toprule
$N$ & point counting reaches & shift-and-square reaches & $N^2/49$ & $Y_N$ (explicit)\\
\midrule
50 & 79 & -- & 51 & 75\\
130 & 223 & 229 & 345 & 222\\
145 & 251 & 293 & 429 & 250\\
200 & 359 & 619 & 816 & 355\\
400 & 739 & 2819 & 3265 & 2129\\
1000 & 1907 & 19213 & 20408 & 17386\\
\bottomrule
\end{tabular}
\caption{The largest prime forced into $S$ by Theorem~\ref{thm:forbidden}(ii), and by
inequality~\eqref{eq:shift} optimised exactly over $H$. Shift-and-square first beats point counting at
$N=130$. See Appendix~\ref{app:comp}.}
\label{tab:forbidden}
\end{table}

\begin{remark}[Reading of Theorem~\ref{thm:forbidden}]\label{rem:honest}
The common difference $b$ can absorb the forced primes. Theorem~\ref{thm:forbidden} is therefore a
statement about the \emph{height of the progression} (or of the model), not about the curve alone.

Point counting alone, range~(ii), forces only $\vartheta(2N)\sim2N$. The shift-and-square range
improves this by a factor of order $N$. That improvement is what makes $\psi(N-1)$ negligible in
Section~\ref{sec:linear} and yields the constant $3/2$; with range~(ii) alone the same argument gives
$7/4$.

The $\sqrt p$ scale is the natural limit of one-variable methods: square-root cancellation is all that
Lemma~\ref{lem:weil} provides. Burgess's bound \cite[Thm.~12.6]{IK} treats $\chi(n)$ with a linear
argument, via \cite[Cor.~11.24]{IK}, and no analogue for $\chi(g(t))$ with $\deg g\ge2$ is known. A random model for runs of squares predicts runs of length about $3\log_2p$,
so the true forbidden range is probably exponential in $N$. Nothing below uses this.
\end{remark}

\begin{remark}[Quartics]
For $m=4$ the same arguments give: every prime $11\le p\le N$ lies in $S$; and every prime
$p\ge N$ with $N>9\sqrt p(1+o(1))$ lies in $S$. For the first claim, a smooth genus-one quartic model
has at most $p+1+2\sqrt p$ points, while Proposition~\ref{prop:counts}(a) gives $2p-4$ affine points.
The second claim is Corollary~\ref{cor:7sqrtp}(a).
\end{remark}

\section{Primes dividing the common difference}\label{sec:pb}

\begin{theorem}[Damped mechanism]\label{thm:damped}
In the model~\eqref{eq:model}, let $p\ge3$ with $v_p(b)=1$, $p\nmid\lc(f)$, and $p\mid y_0$,
$p\mid y_1$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $f(a)\equiv f'(a)\equiv0\pmod p$, so $p\mid\disc f$;
\item every $P_k$ reduces to the singular point $(a\bmod p,0)$ of $C\bmod p$;
\item if $m=3$ and the model is minimal at $p$, then $E$ has bad reduction at $p$.
\end{enumerate}
\end{theorem}

\begin{proof}
All $x_k$ are congruent to $a$ mod $p$, and $p\mid y_0$ gives $f(a)\equiv0$. From $p\mid y_0,y_1$ we
get $p^2\mid f(x_0)$ and $p^2\mid f(x_1)$. Since $x_1=x_0+b$ with $p^2\mid b^2$,
\[
f(x_1)\equiv f(x_0)+bf'(x_0)\pmod{p^2},
\]
so $p^2\mid bf'(x_0)$. As $v_p(b)=1$, this gives $p\mid f'(x_0)$, hence $f'(a)\equiv0$. This proves~(a).

For~(b): $y_k^2=f(x_k)\equiv f(a)\equiv0$, so every $P_k$ reduces to $(a,0)$, which is singular by~(a).

For~(c) (with $m=3$): $\Delta=16\disc f$, and for a model minimal at $p$, bad reduction is equivalent to
$p\mid\Delta$.
\end{proof}

\begin{definition}
Let $p$ divide the common difference of the progression in a model minimal at $p$. The prime $p$ is a
\emph{smooth zero} if every $P_i$ reduces to a nonsingular point mod $p$, and a \emph{damped zero}
otherwise.
\end{definition}

\begin{theorem}[Smooth-prime formula]\label{thm:smoothformula}
Let $p$ be odd and let $y^2=f(x)$ (with $f$ monic) be minimal at $p$. Let $P_i,P_j\in E(\Z_p)$ satisfy
the following:
\begin{itemize}
\item $x_i\equiv x_j\pmod p$;
\item both reduce to nonsingular points;
\item $y_i\equiv\varepsilon y_j\not\equiv0\pmod p$ with $\varepsilon=\pm1$.
\end{itemize}
Then the local pairing $\lambda_p(i,j):=\tfrac14\bigl(\lambda_p(P_i+P_j)-\lambda_p(P_i-P_j)\bigr)$ is
\[
\lambda_p(i,j)=-\varepsilon\cdot\tfrac14v_p(x_i-x_j)\log p .
\]
Here $\lambda_p$ is the local height of \S\ref{subsec:localheights}.
\end{theorem}

\begin{proof}
Take $\varepsilon=+1$. By the addition law,
\[
x(P_i-P_j)=\Bigl(\frac{y_i+y_j}{x_i-x_j}\Bigr)^2-a_2-x_i-x_j .
\]
Here $y_i+y_j\equiv2y_j$ is a unit and $v_p(x_i-x_j)\ge1$, so
$v_p(x(P_i-P_j))=-2v_p(x_i-x_j)$. Hence $P_i-P_j\in E_1$ with level $v_p(x_i-x_j)$.

Reduction is a homomorphism $E_0(\Q_p)\to\widetilde E_{ns}(\F_p)$. The reductions of $P_i$ and $P_j$
coincide and are not $2$-torsion (since $\bar y\ne0$), so $P_i+P_j$ reduces to $2\bar P\ne\bar O$ and
has level $0$.

By (L2) of \S\ref{subsec:localheights},
$\lambda_p(P_i+P_j)-\lambda_p(P_i-P_j)=-v_p(x_i-x_j)\log p$. The case $\varepsilon=-1$ is the same
with the roles of $P_i\pm P_j$ exchanged.
\end{proof}

At a smooth zero all $P_i$ reduce to $\pm\bar P$ for a single $\bar P$, since all the $x_i$ agree mod $p$.
When $\bar P\notin E[2]$, Theorem~\ref{thm:smoothformula} shows that the $p$-adic part of the Gram
matrix is a rank-one sign pattern $-\varepsilon\varepsilon^T$, weighted by $v_p(x_i-x_j)$.

\begin{proposition}[All zeros damped on the nine $8$-term solutions]\label{prop:nine}\textup{(computer-assisted)}
Consider the nine $8$-term solutions listed by their $y$-values $Y_k$ $(0\le k\le7)$ in
Table~\ref{tab:nine}. They were found by a search over cubics with $0\le y_0,\dots,y_3\le300$; the
completeness of that search is not used here. Write $Y_k^2=c_3k^3+c_2k^2+c_1k+c_0$, and use the progression
model
\[
Y^2=X^3+c_2X^2+c_1c_3X+c_0c_3^2,\qquad X_k=c_3k,
\]
which has common difference $b=c_3$. Then:
\begin{itemize}
\item every prime dividing the common difference $d_{\min}$ of the minimal model is damped (23 of
23), of Kodaira types $\mathrm{IV},\mathrm I_3,\mathrm I_4,\mathrm I_7,\mathrm I_8,\mathrm I_{16},
\mathrm I_1^*$;
\item each of the 18 odd damped primes satisfies $v_p(b)=v_p(d_{\min})=1$ and $p\mid Y_k$ for all $k$,
so Theorem~\ref{thm:damped} explains all of them.
\end{itemize}
\end{proposition}

\begin{table}[ht]
\centering\small
\begin{tabular}{ll}
\toprule
$(Y_0,\dots,Y_7)$ & primes of $d_{\min}$ (all damped), Kodaira type\\
\midrule
$(1,7,7,5,1,1,7,13)$ & none ($d_{\min}=1$; this is $5077a1$)\\
$(167,223,223,197,167,167,223,323)$ & $5,7,13$: IV\\
$(3,49,53,45,29,7,21,53)$ & $3$: $\mathrm I_7$; $11$: $\mathrm I_3$\\
$(41,127,139,125,97,71,83,139)$ & $2,7$: IV; $13$: $\mathrm I_3$\\
$(82,121,128,121,110,107,124,163)$ & $2$: $\mathrm I_{16}$; $7$: IV\\
$(31,52,47,34,35,64,107,158)$ & $2$: $\mathrm I_8$; $5,7$: $\mathrm I_4$\\
$(139,23,31,115,173,209,217,181)$ & $2$: $\mathrm I_1^*$; $7,11$: $\mathrm I_4$\\
$(169,157,119,67,55,131,233,349)$ & $2$: $\mathrm I_1^*$; $7,11$: $\mathrm I_4$\\
$(217,251,205,109,17,187,379,595)$ & $3$: IV; $5,7,11$: $\mathrm I_4$\\
\bottomrule
\end{tabular}
\caption{Proposition~\ref{prop:nine}.}\label{tab:nine}
\end{table}

\begin{remark}[Which model to test in]\label{rem:model}
The hypothesis $p\mid y_k$ of Theorem~\ref{thm:damped} is not invariant under changes of coordinates
$y\mapsto y+sx+t$. It must therefore be tested in the progression model, not in a minimal model
reached by such a change. In the progression model it holds for every odd damped prime in
Table~\ref{tab:nine}.
\end{remark}

\begin{proposition}[Smooth zeros exist]\label{prop:smooth}\textup{(computer-assisted)}
Smooth zeros at good primes occur on progressions of length $7$ and $8$, and hence of every length
$\le8$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textbf{Length $7$.} For $r,s\in\Z$ put
\[
A=|r^2-2rs-s^2|,\quad B=|r^2+2rs-s^2|,\quad C=r^2+s^2,\quad c=\frac{B^2-A^2}{12},
\]
and $q(k)=A^2+c\,k(k-4)(k-5)$. Then
\[
q(0)=q(4)=q(5)=A^2,\qquad q(1)=q(2)=q(6)=B^2,\qquad q(3)=C^2 .
\]
The last identity holds because $A^2+B^2=2C^2$. Take $r=343$, $s=1$; all of $A,B,C$ are then even,
and halving them gives
\[
Y=(58481,59167,59167,58825,58481,58481,59167).
\]
This gives a $7$-term integral progression on a curve of rank exactly $7$. The prime $7$ is a smooth
zero: it has good reduction, $v_7(d_{\min})=1$, and the sign vector is $\varepsilon=(+,+,+,-,+,+,+)$.
The other primes of $d_{\min}=34314=2\cdot3\cdot7\cdot19\cdot43$ are damped; $19$ and $43$ have type
IV.
\item \textbf{Length $8$.} With $s=1$, requiring $q(7)=(7B^2-5A^2)/2$ to be a square gives
$W^2=r^4+24r^3+2r^2-24r+1$. This is a genus-one curve with Jacobian
$E'=[0,2,0,-580,1144]$, of rank $1$ with generator $G=(-18,80)$. The map is
$r=(12x-24\pm y)/(284-2x)$.

The point $146G$ gives an $8$-term progression with $Y_k$ of about $8300$ digits. In a model
minimal at $7$ (by Tate's algorithm), $7$ has good reduction, $v_7(b)=1$, all $Y_k$ are $7$-adic
units, and $Y\bmod7$ takes values $\pm1$. So $7$ is a smooth zero.
\end{enumerate}
\end{proposition}

\begin{problem}
Does a $7$-term $x$-progression with no collinear triple have a smooth zero at a good prime? The
family in Proposition~\ref{prop:smooth} has many collinear triples.
\end{problem}

\section{Denominators of non-integral progressions}\label{sec:denominator}

\begin{proposition}[Denominator rule]\label{prop:denom}
Let $y^2=x^3+a_2x^2+a_4x+a_6$ be integral, and let $x_1+x_3=2x_2$ with $x_i=x(P_i)$. Fix a prime $p$ and
put $e_i=\max(0,-v_p(x_i)/2)$ and $e=\max_ie_i$. Assume $e>0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $p$ be odd. Then $e$ is attained at least twice. The pattern $e_1=e_3>e_2$ forces
$p\equiv1\pmod4$. The pattern $e_1=e_2>e_3$ (or $e_2=e_3>e_1$) forces $p\equiv\pm1\pmod8$. In
particular, for $p\equiv3\pmod8$ all three $e_i$ are equal.
\item Let $p=2$ and $a_2=0$. Then $e_1=e_2=e_3$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $e_i>0$. In the formal group, $x=z^{-2}-a_2-a_4z^2-\cdots$ with $v_p(z)=e_i$. Hence
$u_i:=p^{2e_i}x_i=w_i^2(1-a_2z^2-\cdots)$, where $w_i=p^{e_i}/z$ is a unit. So $u_i$ is a unit congruent
to a nonzero square mod $p$. When $a_2=0$ the correction factor is $1+O(z^4)$, so $u_i\equiv1\pmod8$
if $p=2$.

(a) If $e$ were attained only at $i$, then $x_i$ would have strictly smaller valuation than the other
two terms of $x_1+x_3-2x_2=0$. This is impossible.
\begin{itemize}
\item If $e_1=e_3=e>e_2$, then $u_1+u_3=2p^{2e}x_2\equiv0\pmod p$. So $-1$ is a square mod $p$.
\item If $e_1=e_2=e>e_3$, then $u_1\equiv2u_2\pmod p$. So $2$ is a square mod $p$.
\end{itemize}

(b) Use $v_2(2)=1$ and $u_i\equiv1\pmod8$.
\begin{itemize}
\item $e_1=e_3=e>e_2$: then $v_2(u_1+u_3)=1$, while $v_2(2^{2e+1}x_2)\ge3$.
\item $e_1=e_2=e>e_3$: then $v_2(u_1+2^{2e}x_3)=0$, while $v_2(2u_2)=1$.
\item A unique maximum: the same valuation argument as in~(a).
\end{itemize}
All three cases are contradictions.
\end{proof}

\section{The trace inequality}\label{sec:trace}

\begin{lemma}\label{lem:trace}
Let $G$ be real symmetric positive semidefinite of rank $s$. Then $\tr G\le s\,\lmax(G)$. In
particular, if $M$ has unit diagonal, then $N=\tr M\le s\,\lmax(M)$.
\end{lemma}

\begin{proof}
$\tr G$ is the sum of the $s$ nonzero eigenvalues, each of which is at most $\lmax(G)$.
\end{proof}

The Néron--Tate pairing is positive definite on $E(\Q)\otimes\R$, so $\rank G=s$. The quantity that
matters is therefore $\lmax(G)$, not the mean squared cosine. Arguments through
$N^2=(\tr M)^2\le s\tr(M^2)$ (Alon's lemma) lose everything once the typical cosine stays above
$s^{-1/2}$.

\section{Local kernels of positive type}\label{sec:kernels}

\subsection{An antisymmetrised positivity lemma}

\begin{lemma}\label{lem:posdef}
Let $\mathcal G$ be a compact abelian group, and let $F:\mathcal G\to\R$ be continuous and even with
absolutely convergent Fourier series $F=\sum_\chi\widehat F(\chi)\chi$. Assume $\widehat F(\chi)\ge0$
for every character $\chi$ with $\chi^2\ne1$. Then for all $g_1,\dots,g_n\in\mathcal G$ the matrix
\[
S_{ij}=F(g_i-g_j)-F(g_i+g_j)\qquad(1\le i,j\le n)
\]
is positive semidefinite. Its diagonal is $S_{ii}=F(0)-F(2g_i)$. Adding a constant to $F$ does not
change $S$.
\end{lemma}

\begin{proof}
For $c\in\R^n$ put $a_\chi=\sum_ic_i\chi(g_i)$. Then
\[
\sum_{i,j}c_ic_jS_{ij}=\sum_\chi\widehat F(\chi)\bigl(|a_\chi|^2-a_\chi^2\bigr).
\]
Since $F$ is real and even, $\widehat F(\bar\chi)=\widehat F(\chi)\in\R$, and $a_{\bar\chi}=\bar a_\chi$.
Two kinds of terms appear:
\begin{itemize}
\item a real character ($\chi=\bar\chi$) has $a_\chi\in\R$, so its term vanishes;
\item a pair $\{\chi,\bar\chi\}$ with $\chi^2\ne1$ contributes
$\widehat F(\chi)\bigl(2|a_\chi|^2-2\operatorname{Re}a_\chi^2\bigr)=4\widehat F(\chi)(\operatorname{Im}a_\chi)^2\ge0$.
\end{itemize}
A constant only changes the coefficient of the trivial character, which is real.
\end{proof}

\subsection{Local heights}\label{subsec:localheights}

We use the Néron functions $\lambda_v:E(\Q_v)\smallsetminus\{O\}\to\R$ in Silverman's normalisation
\cite[Ch.~VI]{SilATAEC}. They are model-independent, even and continuous. We need the following
facts.
\begin{enumerate}[label=(L\arabic*),leftmargin=*]
\item $\hh(P)=\sum_v\lambda_v(P)$ for $P\in E(\Q)\smallsetminus\{O\}$ \cite[Thm.~VI.2.1]{SilATAEC}.
\item Let $p$ be a prime and use a model minimal at $p$. Let $E_0\supseteq E_1\supseteq E_2\supseteq\cdots$
be the usual filtration of $E(\Q_p)$, where $E_k=\{R:v_p(x(R))\le-2k\}\cup\{O\}$ for $k\ge1$. Define the
level $\ell_p(R)=\max\{k:R\in E_k\}$ (so $\ell_p(R)=0$ if $R\notin E_1$) and
$\gamma_p=\tfrac1{12}v_p(\Delta_{\min})\log p$.
\begin{itemize}
\item For $R\in E_0\smallsetminus\{O\}$: $\lambda_p(R)=\gamma_p+\ell_p(R)\log p$
\cite[Thm.~VI.4.1]{SilATAEC}.
\item For $R\notin E_0$: $\lambda_p(R)=\gamma_p+c_p(\pi R)\log p$, where $\pi:E(\Q_p)\to\Phi_p$ is the
projection to the component group, $c_p(0)=0$, and $c_p$ is even and depends only on the component.
Its values are listed in Table~\ref{tab:cp} \cite[Thm.~5.2]{Sil88}, \cite[\S2]{CPS}.
\end{itemize}
\item Write $E(\C)=\C/\Lambda$ for the lattice $\Lambda$ of the model~\eqref{eq:W}, with
$x=\wp(z)-a_2/3$ and $2y=\wp'(z)$, so $dx/2y=dz$. Then $\Delta(\Lambda)=\Delta_W$, and
\[
\lambda_\infty(z)=-\log\bigl|e^{-\frac12z\eta(z)}\sigma(z)\Delta(\Lambda)^{1/12}\bigr|,
\]
where $\eta$ is the $\R$-linear extension of the quasi-period map \cite[\S VI.3]{SilATAEC}. Since
$\sigma(z)=z+O(z^5)$,
\[
\lambda_\infty(z)+\log|z|\ \longrightarrow\ -\tfrac1{12}\log|\Delta_W|\qquad(z\to0).
\]
\end{enumerate}

\begin{table}[ht]
\centering
\begin{tabular}{llll}
\toprule
type & $\Phi_p(\overline{\F}_p)$ & $-c_p$ on non-zero classes & $\widehat{c_p}(\chi)$, $\chi^2\ne1$\\
\midrule
$\mathrm I_m$ (split) & $\Z/m$ & $i(m-i)/(2m)$ on class $i$ & $1/(4m\sin^2(\pi k/m))$ for $\chi=e(k\cdot/m)$\\
$\mathrm I_m$ (non-split) & $\Phi(\Q_p)\subseteq\Z/2$ & as above & (no such $\chi$)\\
$\mathrm{II},\mathrm{II}^*$ & $0$ & -- & --\\
$\mathrm{III},\mathrm{III}^*$ & $\Z/2$ & $\tfrac14$, $\tfrac34$ & (no such $\chi$)\\
$\mathrm{IV}$, $\mathrm{IV}^*$ & $\Z/3$ & $\tfrac13$, $\tfrac23$ (constant) & $\tfrac19$, $\tfrac29$\\
$\mathrm I_m^*$, $m$ odd & $\Z/4$ & $\tfrac12$ (order $2$), $\tfrac{m+4}8$ (order $4$) & $\tfrac18$\\
$\mathrm I_m^*$, $m$ even & $(\Z/2)^2$ & $\tfrac12$, $\tfrac{m+4}8$, $\tfrac{m+4}8$ & (no such $\chi$)\\
\bottomrule
\end{tabular}
\caption{Component corrections in Silverman's normalisation: half the values of \cite[Table~2]{CPS}, since $\lambda^{\rm CPS}=2\lambda+\tfrac16\log|\Delta|$ \cite[(11)]{CPS}; and
their Fourier coefficients on characters of order $>2$.}\label{tab:cp}
\end{table}

\subsection{Non-archimedean kernels}

For a prime $p$ and an integer $K\ge0$ define $F_{p,K}:E(\Q_p)\to\R$ by
\[
F_{p,K}(R)=c_p(\pi R)\log p+\log p\cdot\min\bigl(\ell_p(R),K\bigr)
=c_p(\pi R)\log p+\log p\sum_{k=1}^K\mathbf 1_{E_k}(R),
\]
with $\ell_p(O)=\infty$, so that $F_{p,K}(O)=K\log p$.

\begin{lemma}\label{lem:padic}
$F_{p,K}$ satisfies the hypotheses of Lemma~\ref{lem:posdef} on $\mathcal G=E(\Q_p)$. Moreover, for
$R\ne O$,
\begin{equation}\label{eq:padicexact}
\lambda_p(R)-F_{p,K}(R)=\gamma_p+\log p\cdot\bigl(\ell_p(R)-K\bigr)^+ .
\end{equation}
\end{lemma}

\begin{proof}
$E(\Q_p)$ is a compact abelian group, and $F_{p,K}$ factors through the finite quotient
$E(\Q_p)/E_{K+1}$, so its Fourier series is a finite sum. $F_{p,K}$ is even because $c_p$ is even and
each $E_k$ is a subgroup.

The indicator of a finite-index subgroup $H$ has Fourier coefficients $[\mathcal G:H]^{-1}\ge0$ on
$H^\perp$ and $0$ elsewhere. The function $c_p\circ\pi$ has coefficient $\widehat{c_p}(\chi)$ on
characters trivial on $E_0$, and $0$ elsewhere. A character $\chi$ of $\Phi_p(\Q_p)$ with $\chi^2\ne1$
is the restriction of characters of $\Phi_p(\overline{\F}_p)$, all of order $>2$. So
Proposition~\ref{prop:cp} below gives $\widehat F_{p,K}(\chi)\ge0$ whenever $\chi^2\ne1$.

Identity~\eqref{eq:padicexact} follows directly from (L2).
\end{proof}

\begin{proposition}[Bad-prime positivity]\label{prop:cp}
For every Kodaira type, $\widehat{c_p}(\chi)\ge0$ for every character $\chi$ of
$\Phi_p(\overline{\F}_p)$ of order $>2$. Here $\widehat c(\chi)=|\Phi|^{-1}\sum_gc(g)\bar\chi(g)$.
\end{proposition}

\begin{proof}
If $\Phi\subseteq(\Z/2)^2$, there is nothing to prove. The remaining cases are as follows.
\begin{itemize}
\item \emph{$\mathrm{IV}$ and $\mathrm{IV}^*$} ($\Phi=\Z/3$). Evenness makes $c$ constant, equal to
$-\alpha<0$, on the two non-zero classes. So
$\widehat c(\chi)=-\tfrac\alpha3(\omega+\bar\omega)=\tfrac\alpha3>0$.
\item \emph{$\mathrm I_m^*$ with $m$ odd} ($\Phi=\Z/4$). Let $\chi(1)=i$. Evenness gives $c(1)=c(3)$,
so $\widehat c(\chi)=\tfrac14\bigl(-ic(1)-c(2)+ic(3)\bigr)=-\tfrac14c(2)=\tfrac18$.
\item \emph{$\mathrm I_m$} ($\Phi=\Z/m$, $c(i)=-i(m-i)/(2m)$). Let $\zeta=e^{-2\pi ik/m}\ne1$. Using
$\sum_{i<m}i\zeta^i=m/(\zeta-1)$ and $\sum_{i<m}i^2\zeta^i=m\bigl(m(\zeta-1)-2\zeta\bigr)/(\zeta-1)^2$,
we get $\sum_{i<m}i(m-i)\zeta^i=2m\zeta/(\zeta-1)^2$. Hence
\[
\widehat c(k)=-\frac1{m}\cdot\frac{\zeta}{(\zeta-1)^2}=\frac1{4m\sin^2(\pi k/m)}>0 .
\]
This was also checked numerically for $m<200$ (Appendix~\ref{app:comp}).
\end{itemize}
\end{proof}

\subsection{The archimedean kernel}

Let $A$ be the covolume of $\Lambda$, and let $\Lambda^*=\{\xi\in\C:\operatorname{Re}(\bar\xi\omega)\in\Z
\ \forall\omega\in\Lambda\}$ be the dual lattice. Characters of $\C/\Lambda$ are
$e_\xi(z)=e^{2\pi i\operatorname{Re}(\bar\xi z)}$ with $\xi\in\Lambda^*$. Let $\omega_1$ be a shortest
nonzero period.

\begin{lemma}[$\lambda_\infty$ is a Green function]\label{lem:green}
In the sense of distributions on $\C$,
\[
\Delta\lambda_\infty=\frac{2\pi}A-2\pi\sum_{\omega\in\Lambda}\delta_\omega .
\]
Consequently $\widehat{\lambda_\infty}(\xi)=1/(2\pi A|\xi|^2)>0$ for $\xi\in\Lambda^*\smallsetminus\{0\}$.
\end{lemma}

\begin{proof}
The function $-\log|\sigma|$ has Laplacian $-2\pi\sum_\omega\delta_\omega$, since $\sigma$ is entire
with simple zeros exactly on $\Lambda$. The term $\log|\Delta|^{1/12}$ is constant.

For the remaining term, write $\eta(z)=\alpha z+\beta\bar z$. The Legendre relation
$\eta(\omega_1)\omega_2-\eta(\omega_2)\omega_1=2\pi i$, with the orientation
$\operatorname{Im}(\bar\omega_1\omega_2)=A$, gives $\beta\cdot2iA=2\pi i$, so $\beta=\pi/A$. Hence
\[
\operatorname{Re}\bigl(\tfrac12z\eta(z)\bigr)=\tfrac12\operatorname{Re}(\alpha z^2)+\tfrac\pi{2A}|z|^2
\]
has Laplacian $2\pi/A$. This gives the formula for $\Delta\lambda_\infty$.

Now let $g=\sum_{\xi\ne0}e_\xi/(2\pi A|\xi|^2)$. By Poisson summation,
$\sum_{\xi\in\Lambda^*}e_\xi=A\sum_\omega\delta_\omega$, so $\Delta g=2\pi/A-2\pi\sum_\omega\delta_\omega$.
Thus $\lambda_\infty-g$ is a $\Lambda$-periodic harmonic distribution, hence constant by Weyl's lemma.
\end{proof}

Let $\nu_\rho$ be the uniform probability measure on the disc $\{|w|\le\rho\}$. Put
$\mu=\nu_\rho*\nu_\rho$, which is radial, supported in $\{|w|\le2\rho\}$, and has second moment
$M_2=\int|w|^2d\mu$. Define the smoothed kernel
\[
F_\infty(z)=\int\lambda_\infty(z+w)\,d\mu(w).
\]

\begin{lemma}[Smoothing]\label{lem:smooth}
Assume $2\rho<|\omega_1|$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $F_\infty$ satisfies the hypotheses of Lemma~\ref{lem:posdef} on $\C/\Lambda$.
\item If $d(z,\Lambda)>2\rho$, then $F_\infty(z)=\lambda_\infty(z)+\tfrac{\pi}{2A}M_2$.
\item $F_\infty(0)=-\log\rho+\tfrac14-\tfrac1{12}\log|\Delta_W|+\tfrac\pi{2A}M_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\widehat F_\infty(\xi)=\widehat{\lambda_\infty}(\xi)|\widehat{\nu_\rho}(\xi)|^2\ge0$. The disc
transform is $\widehat{\nu_\rho}(\xi)=2J_1(2\pi\rho|\xi|)/(2\pi\rho|\xi|)=O(|\xi|^{-3/2})$, so
$\widehat F_\infty(\xi)=O(|\xi|^{-5})$. This is summable over $\Lambda^*$, which makes $F_\infty$
continuous with an absolutely convergent Fourier series. Evenness is inherited from $\lambda_\infty$.

(b) By Lemma~\ref{lem:green}, $w\mapsto\lambda_\infty(z+w)-\tfrac\pi{2A}|w|^2$ is harmonic on
$|w|\le2\rho$. Its average over each circle $|w|=t$ therefore equals its value at $0$. Since $\mu$ is
radial, $\int\lambda_\infty(z+w)\,d\mu=\lambda_\infty(z)+\tfrac\pi{2A}M_2$.

(c) On $|w|<|\omega_1|$, write $\lambda_\infty(w)=-\log|w|+k(w)$. Here $k$ is smooth with
$\Delta k=2\pi/A$, and $k(0)=-\tfrac1{12}\log|\Delta_W|$ by (L3). As in~(b),
$\int k\,d\mu=k(0)+\tfrac\pi{2A}M_2$.

For the logarithmic part, the potential of $\nu_\rho$ is
\[
U(z)=\int-\log|z-w|\,d\nu_\rho(w)=-\log\rho+\tfrac12(1-|z|^2/\rho^2)\qquad(|z|\le\rho).
\]
Since $\nu_\rho$ is symmetric,
$\int-\log|w|\,d\mu=\iint-\log|w_1+w_2|\,d\nu_\rho d\nu_\rho=\int U\,d\nu_\rho=-\log\rho+\tfrac14$.
\end{proof}

\subsection{The general cap and the exact diagonal}

\begin{theorem}[Spectral cap, general form]\label{thm:general}
Let $P_1,\dots,P_n\in E(\Q)$ with $P_i\pm P_j\ne O$ for $i\ne j$ and $2P_i\ne O$. For each place $v$ let
$F_v$ satisfy the hypotheses of Lemma~\ref{lem:posdef} on $E(\Q_v)$, with
$F_v(P_i\pm P_j)=\lambda_v(P_i\pm P_j)-\kappa_v$ ($i\ne j$) for constants $\kappa_v$. Assume $F_v=0$ and
$\kappa_v=\gamma_v$ for all but finitely many $v$. Put
\[
S^v_{ij}=F_v(P_i-P_j)-F_v(P_i+P_j),\qquad D_i=\sum_vS^v_{ii},
\qquad B_i=\sum_v\bigl[\lambda_v(2P_i)+F_v(0)-F_v(2P_i)\bigr].
\]
Then
\[
G\ \preceq\ \diag\bigl(\hh(P_i)+\tfrac14D_i\bigr)=\tfrac14\diag(B_i),
\qquad\text{so}\qquad \lmax(G)\le\tfrac14\max_iB_i .
\]
\end{theorem}

\begin{proof}
For $i\ne j$, (L1) gives
$4G_{ij}=\hh(P_i+P_j)-\hh(P_i-P_j)=\sum_v\bigl(\lambda_v(P_i+P_j)-\lambda_v(P_i-P_j)\bigr)=-\sum_vS^v_{ij}$;
the constants $\kappa_v$ cancel. Hence
\[
4G=\diag(4\hh_i+D_i)-\sum_vS^v,
\]
and each $S^v\succeq0$ by Lemma~\ref{lem:posdef}. Finally, $4\hh_i=\hh(2P_i)=\sum_v\lambda_v(2P_i)$ by
(L1), so $4\hh_i+D_i=B_i$.
\end{proof}

\begin{theorem}[Exact regularised diagonal]\label{thm:exact}
In Theorem~\ref{thm:general}, take the following kernels:
\begin{itemize}
\item at each prime $p$, $F_p=F_{p,K_p}$ with $K_p\ge\max_{i\ne j}\ell_p(P_i\pm P_j)$;
\item at the archimedean place, $F_\infty$ as in Lemma~\ref{lem:smooth}, with
$2\rho<\min(|\omega_1|,\delta)$, where
\[
\delta=\min\bigl\{d(P_i\pm P_j,\Lambda)\ (i\ne j),\ d(2P_i,\Lambda)\bigr\}.
\]
\end{itemize}
Then the hypotheses of Theorem~\ref{thm:general} hold, and
\begin{equation}\label{eq:exact}
B_i=-\log\rho+\tfrac14+\tfrac1{12}\log\Bigl|\frac{\Delta_{\min}}{\Delta_W}\Bigr|
+\sum_p\max\bigl(K_p,\ell_p(2P_i)\bigr)\log p .
\end{equation}
\end{theorem}

\begin{proof}
The hypotheses hold by Lemmas~\ref{lem:padic} and~\ref{lem:smooth}(a),(b), with
$\kappa_p=\gamma_p$ and $\kappa_\infty=-\tfrac\pi{2A}M_2$. For all but finitely many $p$ every level
involved is $0$; take $K_p=0$ there, and then $F_p=0$.

At a prime $p$, \eqref{eq:padicexact} applied to $2P_i$ gives
\[
\lambda_p(2P_i)+F_p(0)-F_p(2P_i)=\gamma_p+\max\bigl(K_p,\ell_p(2P_i)\bigr)\log p .
\]
At $\infty$, Lemma~\ref{lem:smooth}(b),(c) gives
\[
\lambda_\infty(2P_i)+F_\infty(0)-F_\infty(2P_i)=-\log\rho+\tfrac14-\tfrac1{12}\log|\Delta_W| .
\]
Sum over all places and use $\sum_p\gamma_p=\tfrac1{12}\log|\Delta_{\min}|$.
\end{proof}

\begin{remark}\label{rem:cancel}
Three features of~\eqref{eq:exact} are worth noting.
\begin{itemize}
\item The component corrections $c_p$ have cancelled. Bad primes enter only through positivity
(Proposition~\ref{prop:cp}) and through levels. In particular no bound for the local height
differences $\alpha_p$ of \cite{CPS} is needed.
\item The archimedean smoothing is \emph{exact} on the off-diagonal entries, because $\lambda_\infty$
has constant Laplacian away from $\Lambda$. Smoothing is therefore two-sided automatically: it holds
for test vectors of every sign pattern.
\item The only analytic input is the separation $\delta$.
\end{itemize}
\end{remark}

\subsection{Archimedean separation}

\begin{proposition}[Distance lemma]\label{prop:arch}
For the model~\eqref{eq:W}, define
\[
\kappa_\infty:=\max\Bigl(\sup_{Q\in E(\C)\smallsetminus\{O\}}\bigl[-\log d(Q,\Lambda)-\tfrac12\log\max(1,|x(Q)|)\bigr],\ -\log|\omega_1|\Bigr).
\]
Then
\[
\kappa_\infty\le 2+\tfrac1{12}\bigl(\log|\Delta_W|+\log^+|j|\bigr)+\tfrac12\log(1+|a_2|/3)\le 3.61+\tfrac43\log H_f .
\]
\end{proposition}

\begin{proof}
Write $\Lambda=\omega_1\Lambda_\tau$ with $\Lambda_\tau=\Z+\tau\Z$, where $\tau$ lies in the standard
fundamental domain: $|\tau|\ge1$, $|\operatorname{Re}\tau|\le\tfrac12$, and $y=\operatorname{Im}\tau\ge\sqrt3/2$.

\emph{Step 1: the normalised lattice.} We claim that for all $z\notin\Lambda_\tau$,
\[
-\log d(z,\Lambda_\tau)-\tfrac12\log\max(1,|\wp_\tau(z)|)\le c_0:=1.68 .
\]
The nonzero points of $\Lambda_\tau$ have mutual distances $\ge1$. Discs of radius $\tfrac12$ around
them are therefore disjoint, so $\#\{\omega\ne0:|\omega|\le R\}\le4(R+\tfrac12)^2$. Partial summation
then gives $\sum_{\omega\ne0}|\omega|^{-3}\le19$.

For $|w|\le\tfrac14$ and $\omega\ne0$,
\[
|(w-\omega)^{-2}-\omega^{-2}|\le4|w|/|\omega|^3,\qquad\text{so}\qquad|\wp_\tau(w)-w^{-2}|\le76|w|.
\]
Put $r_1=152^{-1/3}\approx0.187$. If $|w|<r_1$, then $|\wp_\tau(w)|\ge\tfrac12|w|^{-2}>1$.

Now let $d=d(z,\Lambda_\tau)$.
\begin{itemize}
\item If $d<r_1$, write $z=\omega_0+w$ with $|w|=d$. Then the left side is at most
$-\log d-\tfrac12\log(\tfrac12d^{-2})=\tfrac12\log2$.
\item If $d\ge r_1$, the left side is at most $-\log r_1<1.68$.
\end{itemize}

\emph{Step 2: rescaling.} We have $d(z,\Lambda)=|\omega_1|\,d(z/\omega_1,\Lambda_\tau)$ and
$\wp_\Lambda(z)=\omega_1^{-2}\wp_\tau(z/\omega_1)$. Also $|\wp_\Lambda|\le|x|+|a_2|/3$, so
\[
\max(1,|\wp_\Lambda|)\le(1+|a_2|/3)\max(1,|x|),
\qquad
\max(1,|\omega_1|^{-2}|\wp_\tau|)\ge\min(1,|\omega_1|^{-2})\max(1,|\wp_\tau|).
\]
Combining these with Step~1 gives
\[
-\log d(Q,\Lambda)-\tfrac12\log\max(1,|x(Q)|)\le c_0+\max(0,-\log|\omega_1|)+\tfrac12\log(1+|a_2|/3).
\]

\emph{Step 3: bounding $-\log|\omega_1|$.} Homogeneity gives
$\Delta(\Lambda)=\omega_1^{-12}\Delta(\Lambda_\tau)$, and
$\Delta(\Lambda_\tau)=(2\pi)^{12}q\prod_n(1-q^n)^{24}$ with $|q|=e^{-2\pi y}\le e^{-\pi\sqrt3}$. So
$|\Delta(\Lambda_\tau)|\ge0.9(2\pi)^{12}e^{-2\pi y}$.

For the $j$-invariant, $j(\tau)=q^{-1}+744+\sum_{n\ge1}c_nq^n$ with $c_n>0$. Hence
\[
\Bigl|\sum c_nq^n\Bigr|\le j(i\sqrt3/2)-e^{\pi\sqrt3}-744<1335,
\]
so $|j|\ge e^{2\pi y}-2079$. Therefore $2\pi y\le\log^+|j|+\log2080$, and
\[
-\log|\omega_1|=\tfrac1{12}\bigl(\log|\Delta_W|-\log|\Delta(\Lambda_\tau)|\bigr)
\le\tfrac1{12}\bigl(\log|\Delta_W|+\log^+|j|\bigr)-1.19 .
\]
This bounds both terms in the definition of $\kappa_\infty$.

\emph{Step 4: in terms of $H_f$.} We have $|\disc f|\le54H_f^4$, so $\log|\Delta_W|\le\log864+4\log H_f$.
Also $|c_4|=|16a_2^2-48a_4|\le64H_f^2$ and $|\Delta_W|\ge1$, so $\log^+|j|\le3\log(64H_f^2)$.
\end{proof}

\subsection{Integral progressions}

\begin{theorem}[Spectral cap for integral progressions]\label{thm:cap}
Let $W$ be as in~\eqref{eq:W}, and let $P_0,\dots,P_{N-1}\in E(\Z)$ with $x_i=a+ib$, $b\ne0$, $N\ge3$. Let
$I\subseteq\{0,\dots,N-1\}$ be any set of indices with $y_i\ne0$ for $i\in I$, and let
$G_I=(\langle P_i,P_j\rangle)_{i,j\in I}$. Then, with $L=\log X$,
\begin{align*}
\lmax(G_I)\ &\le\ \tfrac14\Bigl(3L+\psi(N-1)+\kappa_\infty+\tfrac72\log H_f+3.58\Bigr)\\
&\le\ \tfrac34L+\tfrac14\psi(N-1)+\tfrac54\log H_f+2 .
\end{align*}
\end{theorem}

\begin{proof}
Let $u\in\Z$ be such that $\Delta_W=u^{12}\Delta_{\min}$. Write $u_p=v_p(u)$, so that
$\sum_pu_p\log p=\tfrac1{12}\log|\Delta_W/\Delta_{\min}|$. Write
$\ell_p^W(R)=\max(0,-\tfrac12v_p(x(R)))$, with $x$ the coordinate of $W$.

\emph{Step 1: comparing levels.} The model $W$ is obtained from a minimal model by $x=u^2x'+r$ with
$r\in\Z$ \cite[VII.1.3]{SilAEC}. If $R\in E_k$ with $k>u_p$, then $v_p(x(R))=2u_p-2k<0$. Hence
$\ell_p(R)\le\ell_p^W(R)+u_p$ for every $R$.

\emph{Step 2: levels of $P_i\pm P_j$.} Put $D=x_i-x_j=(i-j)b$, and let $u_\pm=x(P_i\pm P_j)$. A direct
computation (also verified symbolically, Appendix~\ref{app:comp}) gives
\[
(u_++u_-)D^2=2\bigl[(x_i+x_j)(x_ix_j+a_4)+2a_2x_ix_j+2a_6\bigr],
\qquad
u_+u_-D^2=(x_ix_j-a_4)^2-4a_6(x_i+x_j)-4a_2a_6 .
\]
Both right-hand sides are integers, so $v_p(u_++u_-)$ and $v_p(u_+u_-)$ are at least $-2v_p(D)$.
If $v_p(u_+)$ and $v_p(u_-)$ are both negative, the product bound gives
$\ell_p^W(u_+)+\ell_p^W(u_-)\le v_p(D)$. If exactly one is negative, the sum bound gives the same
inequality. Hence
$\ell_p^W(P_i+P_j)+\ell_p^W(P_i-P_j)\le v_p(D)\le v_p(b)+m_p(N-1)$.

\emph{Step 3: levels of $2P_i$.} We have
$x(2P)=\bigl(x^4-2a_4x^2-8a_6x+a_4^2-4a_2a_6\bigr)/(4y^2)$, so $\ell_p^W(2P_i)\le v_p(2y_i)$.

\emph{Step 4: choice of $K_p$ and summation.} Take $K_p=u_p+v_p(b)+m_p(N-1)$. This is admissible by
Steps 1--2. By Step~3,
\[
\max\bigl(K_p,\ell_p(2P_i)\bigr)\le u_p+v_p(b)+m_p(N-1)+v_p(2y_i).
\]
Summing over $p$, the term $\sum u_p\log p$ cancels the term $\tfrac1{12}\log|\Delta_{\min}/\Delta_W|$
in~\eqref{eq:exact}. This leaves
\begin{equation}\label{eq:Bi}
B_i\le-\log\rho+\tfrac14+\log|b|+\psi(N-1)+\log|2y_i|.
\end{equation}

\emph{Step 5: archimedean separation.} Since $X\ge(N-1)|b|/2\ge|b|\ge1$, we have $X^3/b^2\ge X\ge1$, and
$y_i^2=f(x_i)\le H_fX^3$. We bound $|x(Q)|$ for each point that enters $\delta$.
\begin{itemize}
\item \emph{$Q=P_i\pm P_j$.} By the addition law,
$|x(P_i\pm P_j)|\le4H_fX^3/b^2+|a_2|+2X\le7H_fX^3/b^2$, using $H_f+2X\le3H_fX^3/b^2$.
\item \emph{$Q=2P_i$.} Every root of $f$ has absolute value at most $H_f$. If $|x_i|\ge2H_f$, then
$|f(x_i)|\ge|x_i|^3/8$, and the numerator of $x(2P_i)$ is at most $8H_f^2|x_i|^4$; so
$|x(2P_i)|\le16H_f^2X$. If $|x_i|<2H_f$, then $|y_i|\ge1$, so $|x(2P_i)|\le2H_f^2(2H_f)^4=32H_f^6$.
In either case $|x(2P_i)|\le48H_f^6X^3/b^2$.
\end{itemize}

Let $M=48H_f^6X^3/b^2\ge1$, so that $\max(1,|x(Q)|)\le M$ for every $Q$ entering $\delta$.
Proposition~\ref{prop:arch} gives $-\log\delta\le\tfrac12\log M+\kappa_\infty$ and
$-\log|\omega_1|\le\kappa_\infty$. Since~\eqref{eq:Bi} holds for every admissible
$\rho<\tfrac12\min(\delta,|\omega_1|)$, we may let $\rho$ increase to this value:
\[
-\log\bigl(\tfrac12\min(\delta,|\omega_1|)\bigr)\ \le\ \log2+\kappa_\infty+\tfrac12\log M
=\log2+\kappa_\infty+\tfrac12\log48+3\log H_f+\tfrac32L-\log|b| .
\] Combine this with~\eqref{eq:Bi} and
$\log|2y_i|\le\log2+\tfrac12\log H_f+\tfrac32L$. The $\log|b|$ terms cancel, and we get
\[
B_i\le3L+\psi(N-1)+\kappa_\infty+\tfrac72\log H_f+(2\log2+\tfrac12\log48+\tfrac14).
\]
The constant in parentheses is less than $3.58$. Now apply Theorem~\ref{thm:general} to the points
$P_i$, $i\in I$; the hypotheses $P_i\pm P_j\ne O$ and $2P_i\ne O$ hold because the $x_i$ are distinct
and $y_i\ne0$. The final form follows from Proposition~\ref{prop:arch}.
\end{proof}

\begin{corollary}[Height form]\label{cor:hform}
Let $C^-(E)=\sup_{P\in E(\Q)\smallsetminus\{O\}}\bigl(\tfrac12h(x(P))-\hh(P)\bigr)$. Silverman
\cite[Thm.~1.1]{Sil90} gives $C^-(E)\le\tfrac1{24}h(j)+\mu(E)+0.973$, where
$\mu(E)=\tfrac1{12}h(\Delta)+\tfrac1{12}h_\infty(j)+\tfrac12h_\infty(b_2/12)+\tfrac12\log2^*$. For the
model~\eqref{eq:W} we have $b_2=4a_2$, $h(\Delta)\le\log864+4\log H_f$ and
$h(j),h_\infty(j)\le\log\max(|c_4|^3,|\Delta_W|)\le12.48+6\log H_f$. Hence
\begin{equation}\label{eq:Cminus}
C^-(E)\le3.45+\tfrac{19}{12}\log H_f .
\end{equation}
In the setting
of Theorem~\ref{thm:cap},
\[
\lmax(G_I)\le\tfrac32\max_i\hh(P_i)+\tfrac14\psi(N-1)+\tfrac32C^-(E)+\tfrac54\log H_f+2 .
\]
\end{corollary}

\begin{proof}
Take $i^*$ with $|x_{i^*}|=X$. Then $\tfrac12L=\tfrac12h(x_{i^*})\le\hh(P_{i^*})+C^-(E)$.
\end{proof}

\begin{remark}[Numerical check]\label{rem:capcheck}
Theorem~\ref{thm:exact}, with the actual levels and the actual $\delta$, was tested on $104$ integral
progressions of length $\ge4$. These were all such progressions on the curves
$y^2=x^3+a_2x^2+a_4x+a_6$ with $a_2\in\{0,\pm1,2\}$, $|a_4|,|a_6|\le60$ and $-60\le x<200$.

The ratio $\lmax(G)/\tfrac14\max_iB_i$ never exceeded $0.819$. The ratio of $\lmax(G)$ to the explicit
bound of Theorem~\ref{thm:cap} never exceeded $0.27$.

On the $8$-term progression $x=-12,-8,\dots,16$ on $y^2=x^3-112x+400$ (which is $5077a1$), and on its
rescalings $x\mapsto u^2x$ for $u=2,3,5,6$ (non-minimal models), the exact ratio was the same in every
model: $0.626$. This is consistent with the model independence of~\eqref{eq:exact}. See
Appendix~\ref{app:comp}.
\end{remark}

\begin{remark}[The archimedean diagonal place by place]\label{rem:Dinf}
The archimedean contribution to the diagonal has the heuristic size
$D_i^\infty\approx\tfrac32\log X-\log|b|-\tfrac12\log|x_i|$. Lemma~\ref{lem:smooth} gives it
exactly:
\[
D_i^\infty=S^\infty_{ii}=F_\infty(0)-F_\infty(2P_i)
=-\log\rho+\tfrac14-\tfrac1{12}\log|\Delta_W|-\lambda_\infty(2P_i).
\]
To recover the heuristic size:
\begin{itemize}
\item Insert $-\log\rho\le\tfrac32L-\log|b|+\kappa_\infty+\tfrac12\log48+3\log H_f+\log2$ from Step~5 of
Theorem~\ref{thm:cap}.
\item If $|x_i|\ge8H_f$, the duplication formula gives $|x(2P_i)|\ge|x_i|/6$.
\item A lower bound
$\lambda_\infty(Q)\ge\tfrac12\log\max(1,|x(Q)|)-\tfrac1{12}\log|\Delta_W|-O(1+\log H_f)$ is the
archimedean half of the explicit height-difference bounds \cite[Thm.~5.5]{Sil90} (after the normalisation change \cite[(11)]{CPS}), \cite[\S\S7--10]{CPS}.
\end{itemize}
Together these give
\[
D_i^\infty\le\tfrac32L-\log|b|-\tfrac12\log|x_i|+O(1+\log H_f),
\]
Theorem~\ref{thm:cap} does not
use this per-place form. It sums $\lambda_v(2P_i)$ over all places into $4\hh(P_i)$, so no
archimedean height-difference bound enters the cap itself.
\end{remark}

\begin{remark}[Other integral cubic models]\label{rem:models}
Every integral cubic model reduces to~\eqref{eq:W} without changing the points, the span, or the fact
that the $x$-coordinates form a progression.
\begin{itemize}
\item For $y^2=cx^3+a_2x^2+a_4x+a_6$, the substitution $(X,Y)=(cx,cy)$ gives
$Y^2=X^3+a_2X^2+ca_4X+c^2a_6$. The new progression has difference $cb$, and $H\le c^2H_f$.
\item For a general Weierstrass equation, the substitution $(X,Y)=(4x,4(2y+a_1x+a_3))$ gives
$Y^2=X^3+b_2X^2+8b_4X+16b_6$. The new progression has difference $4b$, and the new height is
polynomial in the old coefficients.
\end{itemize}
So Theorem~\ref{thm:cap} and Section~\ref{sec:linear} apply to all integral cubic models, with
$\log H_f$ replaced by $O(1+\log H)$. Quartic models $y^2=g(x)$ are different: the map to the Jacobian
does not carry progressions to progressions, so they are left open (Section~\ref{sec:status}).
\end{remark}

\section{The linear bound}\label{sec:linear}

\begin{lemma}\label{lem:spacing}
For an integer progression $x_i=a+ib$ $(0\le i<N)$ with $X=\max|x_i|$, all but at most one index
satisfy $|x_i|\ge X/(2N)$.
\end{lemma}

\begin{proof}
Write $x_i=b(i-t)$ with $t=-a/b\in\R$, and let $M=\max_i|i-t|=X/|b|$. Let $i_0$ be an index nearest
to $t$; every other index has $|i-t|\ge\tfrac12$.
\begin{itemize}
\item If $M\le N$, then $|i-t|/M\ge1/(2N)$.
\item If $M>N$, then $t$ lies outside $[0,N-1]$, so $|i-t|\ge M-(N-1)$ for every $i$, and
$(M-N+1)/M>1/N$.
\end{itemize}
\end{proof}

\begin{theorem}[Linear bound, explicit form]\label{thm:linear}
Let $W$ be as in~\eqref{eq:W}, and let $P_0,\dots,P_{N-1}\in E(\Z)$ with $x_i=a+ib$, $b\ne0$, $N\ge12$.
Let $s$ be the span rank. Then
\begin{enumerate}[label=\textup{(\alph*)}]
\item $L\ \ge\ \log|b|\ \ge\ \vartheta(Y_N)-\log6-\log|\disc f|$;
\item $(N-4)\bigl(\tfrac12L-\tfrac12\log(2N)-C^-(E)\bigr)\ \le\ s\bigl(\tfrac34L+\tfrac14\psi(N-1)+\tfrac54\log H_f+2\bigr)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Corollary~\ref{cor:height} with $\lc(f)=1$ gives the second inequality. The first is $X\ge|b|$.

(b) Let $I$ be the set of indices $i\ne i_0$ (with $i_0$ from Lemma~\ref{lem:spacing}) such that
$y_i\ne0$. At most three $x_i$ are roots of $f$, so $|I|\ge N-4$. For $i\in I$,
\[
\hh(P_i)\ge\tfrac12\log\max(1,|x_i|)-C^-(E)\ge\tfrac12L-\tfrac12\log2N-C^-(E).
\]
The principal submatrix $G_I$ has rank $\le s$. Lemma~\ref{lem:trace} and Theorem~\ref{thm:cap} give
\[
\textstyle\sum_{i\in I}\hh(P_i)=\tr G_I\le s\,\lmax(G_I).
\]
If the bracket on the left of~(b) is negative, (b) holds trivially.
\end{proof}

\begin{corollary}\label{cor:32}
If $N\to\infty$ along a sequence of integral progressions on models with $\log H_f=o(N^2)$, then
\[
N\le\bigl(\tfrac32+o(1)\bigr)s\le\bigl(\tfrac32+o(1)\bigr)r .
\]
\end{corollary}

\begin{proof}
We have $|\disc f|\le54H_f^4$, and $\vartheta(Y_N)=(1+o(1))N^2/49$. So~(a) gives
$L\ge(1-o(1))N^2/49$. Every other term in~(b) is $o(L)$: $\psi(N-1)\le1.04N$ \cite[Lemma~4.3]{HS}, \cite{RS}, $\log2N$,
$\log H_f$, and $C^-(E)$ by~\eqref{eq:Cminus}. Dividing~(b) by $L$ gives $N-4\le s\,(\tfrac32+o(1))$.
\end{proof}

\begin{corollary}[General form]\label{cor:general}
For every $\varepsilon>0$ there is an effective $C_\varepsilon$ such that every integral $x$-progression
on a model~\eqref{eq:W} satisfies
\[
N\le\bigl(\tfrac32+\varepsilon\bigr)s+C_\varepsilon\sqrt{1+\log H_f}.
\]
\end{corollary}

\begin{proof}
Choose $K=K(\varepsilon)$ and $N_1=N_1(\varepsilon)$ large. Suppose $N\ge N_1$ and
$N^2\ge K(1+\log H_f)$. Then by Theorem~\ref{thm:linear}(a), $L\ge N^2/60$ once $K$ and $N_1$ are
large. Moreover, by~\eqref{eq:Cminus}, $C^-(E)+\tfrac54\log H_f+2\le6(1+\log H_f)\le6N^2/K\le360L/K$, and $\psi(N-1)\le 63L/N$.
So the ratio of the bracket on the right of~(b) to the bracket on the left is at most
$\tfrac32+\varepsilon$, and $N\le(\tfrac32+\varepsilon)s+4$.

Otherwise $N<\max\bigl(N_1,\sqrt{K(1+\log H_f)}\bigr)$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{lrrrrrrrrr}
\toprule
$N$ & 20 & 50 & 100 & 150 & 200 & 500 & 1000 & 5000 & $\infty$\\
\midrule
bound on $(N-4)/s$ & 3.10 & 2.03 & 1.89 & 1.78 & 1.69 & 1.56 & 1.53 & 1.505 & $3/2$\\
\bottomrule
\end{tabular}
\caption{The ratio $\bigl(\tfrac34L+\tfrac14\psi(N-1)\bigr)/\bigl(\tfrac12L-\tfrac12\log2N\bigr)$ with $L$
the forced lower bound (curve constants omitted, i.e.\ $H_f$ bounded). The forced primes are those of
Table~\ref{tab:forbidden}, optimised exactly. With point counting alone the ratio would tend to $7/4$.}
\label{tab:ratio}
\end{table}

\begin{remark}
The theorem is vacuous for every known example: all have $N\le8$ on cubics, and $N\le14$ on quartics
(MacLeod \cite{MacL}). It becomes meaningful around $N\approx50$, provided $\log H_f$ is small compared
with $N^2$.

The constant $\tfrac32$ is the limit of the method. The diagonal~\eqref{eq:exact} contains the
separation term ($\approx\tfrac32L-\log|b|$) and the denominator of $x(2P_i)$ ($\approx\tfrac32L$),
while the trace only sees $\hh\approx\tfrac12L$. The cosine bound $\lmax(M)\le\tfrac32$ is attained in
the function-field example~\ref{ex:A2A1}.
\end{remark}

\begin{corollary}[Families]\label{cor:families}
For fixed $\varepsilon>0$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Quadratic twists.} Fix $y^2=f(x)$ as in~\eqref{eq:W}, and for squarefree $D$ consider
the twist model $y^2=x^3+Da_2x^2+D^2a_4x+D^3a_6$. It has $H\le|D|^3H_f$. So its longest integral
progression satisfies
\[
\beta_{\rm int}\le(\tfrac32+\varepsilon)\,r(E^{(D)})+O_{\varepsilon,E}\bigl(\sqrt{\log|D|}\bigr)\ \ll_E\ \omega(D)+\sqrt{\log|D|},
\]
using $r(E^{(D)})\ll_E1+\omega(D)$ from a $2$-descent.
\item \emph{Mordell and congruent-number curves.} On $y^2=x^3+n$ and on $y^2=x^3-n^2x$, integral
progressions satisfy $\beta_{\rm int}\le(\tfrac32+\varepsilon)r+O_\varepsilon(\sqrt{\log|n|})$.
\end{enumerate}
\end{corollary}

\section{Function fields: the exact version}\label{sec:ff}

Let $\mathcal S\to\mathbb P^1$ be an elliptic surface over $\C$ with zero section $O$, arithmetic genus
$\chi$, and minimal Weierstrass equation $y^2=x^3+A_2x^2+A_4x+A_6$ with $\deg A_k\le k\chi$. Assume all
singular fibres are irreducible.

A section $P$ is \emph{integral} ($P\cdot O=0$) exactly when $x(P),y(P)$ are polynomials of degree
$\le2\chi$ and $\le3\chi$ respectively. For such sections, Shioda's formula
\cite{Shioda}, \cite[Ch.~6]{SchuettShioda} reads
\[
\langle P,Q\rangle=\chi-(P\cdot Q)\quad(P\ne Q),\qquad\langle P,P\rangle=2\chi .
\]

\begin{theorem}[Exact colouring formula]\label{thm:ff}
Let $P_0,\dots,P_{N-1}$ be integral sections with $x_i=a+ib$, where $a,b\in\C[t]$ and $b\ne0$. Regard $b$
as a section of $\mathcal O(2\chi)$, with zeros $v$ of multiplicity $e_v$ (including $\infty$ with
multiplicity $2\chi-\deg b$), so that $\sum_ve_v=2\chi$. Assume $y_i(v)\ne0$ for all $i$ and $v$. Fix a
square root $\eta_v$ of the common value $f_v(a(v))$, and put $c_v(i)=y_i(v)/\eta_v\in\{\pm1\}$. Then
\[
\langle P_i,P_j\rangle=-\tfrac12\sum_ve_v\,c_v(i)c_v(j)\quad(i\ne j),\qquad\langle P_i,P_i\rangle=2\chi .
\]
Equivalently, the cosine matrix is $M=\tfrac12(3I-C)$ with $C=\sum_vw_vc_vc_v^T$ and
$w_v=e_v/2\chi$, so that $\sum_vw_v=1$.
\end{theorem}

\begin{proof}
Two distinct integral sections can meet only over points where $x_i=x_j$. Since
$x_i-x_j=(i-j)b$ and $i-j\in\C^\times$, these are exactly the zeros of $b$.

Over a finite zero $v$, $y_i(v)^2=y_j(v)^2=f_v(a(v))\ne0$, so the sections meet iff
$c_v(i)=c_v(j)$. At the common point $\partial_y(y^2-f)=2y\ne0$, so $(t,x)$ are local coordinates on
$\mathcal S$. The sections are the graphs $x=x_i(t)$ and $x=x_j(t)$, and their intersection
multiplicity is $\operatorname{ord}_v(x_i-x_j)=e_v$. At $\infty$, use the chart $s=1/t$,
$X=s^{2\chi}x$, $Y=s^{3\chi}y$; the same computation gives $e_\infty=2\chi-\deg b$.

Hence
\[
P_i\cdot P_j=\sum_ve_v\,\mathbf 1[c_v(i)=c_v(j)]=\chi+\tfrac12\sum_ve_vc_v(i)c_v(j).
\]
Substitute this into Shioda's formula.
\end{proof}

\begin{corollary}\label{cor:ff}
In the setting of Theorem~\ref{thm:ff}:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $N\le3/\max_vw_v\le6\chi$, and $N\le\tfrac32s$. Here $s\le\rho-2\le10\chi-2$ by Shioda--Tate.
\item If $\chi=1$ (rational elliptic surfaces), then $N\le6$. Equality forces two simple zeros with
$c_1\perp c_2$, $s=4$, and a relation lattice of dimension $2$.
\item A double zero of $b$ gives $C=cc^T$, so $N\le3$, and $N=3$ forces a dependence.
\end{enumerate}
\end{corollary}

\begin{proof}
$M\succeq0$ forces $\lmax(C)\le3$. Since $C\succeq w_vc_vc_v^T$, we have $\lmax(C)\ge w_vN$.
Also $\max_v w_v\ge1/(2\chi)$, because there are at most $2\chi$ zeros. Next, $C\succeq0$ gives
$\lmax(M)\le\tfrac32$, and Lemma~\ref{lem:trace} gives $N\le s\lmax(M)\le\tfrac32 s$.

For (b) with $N=6$: we need $w_1=w_2=\tfrac12$ and $\lmax(C)=3$. The nonzero eigenvalues of
$\tfrac12(c_1c_1^T+c_2c_2^T)$ are $\tfrac12(6\pm|c_1\cdot c_2|)$, so $c_1\cdot c_2=0$. Then $C$ has the
eigenvalue $3$ twice, so $M$ has nullity $2$ and $s=4$.

For (c): if $C=cc^T$, then $\lmax(C)=N\le3$, and $N=3$ gives $\lmin(M)=0$.
\end{proof}

\begin{example}[An $A_2\oplus A_1$ progression]\label{ex:A2A1}\textup{(computer-assisted)}
On the rational elliptic surface
\[
y^2=x^3+(22t^2-46t+13)x^2+(8t^4-24t^3+9t^2+4t-2)x+(t^3-2t^2-4t+1)^2,
\]
whose discriminant is squarefree of degree $12$ (so all fibres are $\mathrm I_1$), the sections
\[
x=-t,0,t\quad\text{with}\quad y=t^3-6t^2+3t-1,\ \ t^3-2t^2-4t+1,\ \ t^3+2t^2-5t+1
\]
are integral. Here $b=t$ has simple zeros at $0$ and $\infty$, with colourings $(-,+,+)$ and
$(+,+,+)$. Theorem~\ref{thm:ff} gives the Gram matrix
$\left(\begin{smallmatrix}2&0&0\\0&2&-1\\0&-1&2\end{smallmatrix}\right)$, of type $A_2\oplus A_1$, with
$\lmax(M)=\tfrac32$.
\end{example}

\subsection{Realising sign data: rational and $K3$ surfaces}

Throughout this subsection, a $3$-term progression is indexed by $i\in\{-1,0,1\}$, with $x_i=a+ib$.
Replacing $P_i$ by $-P_i$ leaves the $x$-progression unchanged and flips $c_v(i)$ at every zero $v$
simultaneously. We call two sets of sign data \emph{equivalent} if they differ by such flips, by a
global sign at a single zero (the choice of $\eta_v$), and by relabelling the zeros.

\begin{lemma}[Interpolation criterion]\label{lem:interp}
Let $a,b\in\C[t]$ with $\deg a\le2\chi$, and let $b$ be squarefree of degree exactly $2\chi$, with
zeros $v_1,\dots,v_{2\chi}$. Let $y_{-1},y_0,y_1\in\C[t]$ have degree $\le3\chi$. Then there is a monic
cubic $f=x^3+A_2x^2+A_4x+A_6$ with $\deg A_k\le k\chi$ and $y_i^2=f(a+ib)$ for $i=-1,0,1$ if and only
if, at every zero $v$ of $b$,
\begin{equation}\label{eq:interp}
y_{-1}(v)^2=y_0(v)^2=y_1(v)^2\qquad\text{and}\qquad
\bigl(y_1y_1'-2y_0y_0'+y_{-1}y_{-1}'\bigr)(v)=0 .
\end{equation}
If $y_0(v)\ne0$ and $y_i(v)=c_v(i)\eta_v$, the second condition is the linear condition
$c_v(1)y_1'(v)-2c_v(0)y_0'(v)+c_v(-1)y_{-1}'(v)=0$.
\end{lemma}

\begin{proof}
Lagrange interpolation at the three nodes $a-b,a,a+b$ shows that every monic cubic through the
three points $(x_i,y_i^2)$ has the form
\[
f(x)=(x-a+b)(x-a)(x-a-b)+y_0^2+(x-a)D_1+(x-a)^2D_2,
\]
where
\[
D_1=\frac{y_1^2-y_{-1}^2}{2b},\qquad D_2=\frac{y_1^2-2y_0^2+y_{-1}^2}{2b^2},
\]
and this $f$ is unique. So $f$ has polynomial coefficients if and only if $b\mid y_1^2-y_{-1}^2$ and
$b^2\mid y_1^2-2y_0^2+y_{-1}^2$. Since $b$ is squarefree, these divisibilities are exactly the
conditions~\eqref{eq:interp}. The first condition gives the value conditions, and the derivative of
the second-difference numerator gives the derivative condition.

The degree bounds are then automatic. The numerators have degree $\le6\chi$ and $\deg b=2\chi$, so
$\deg D_2\le2\chi$ and $\deg D_1\le4\chi$. Expanding $f$ in powers of $x$ gives $\deg A_2\le2\chi$,
$\deg A_4\le4\chi$ and $\deg A_6\le6\chi$.
\end{proof}

So the progressions with prescribed sign data at the zeros of $b$ form a linear family. There are
$3$ linear conditions per zero, on $3(3\chi+1)$ coefficients. ``All fibres $\mathrm I_1$'' ($\Delta$
squarefree of degree $12\chi$, which in particular makes the Weierstrass model minimal and all fibres
irreducible) is a Zariski-open condition on this family. Hence a single member with all fibres
$\mathrm I_1$ shows that the generic member has all fibres $\mathrm I_1$ too.

\begin{theorem}[$3$-term types on rational elliptic surfaces]\label{thm:types}
Let $\chi=1$, and assume all singular fibres are irreducible.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Classification.} Suppose $b$ has two simple zeros $v_1,v_2$. Up to equivalence, the sign
data are classified by $d=c_{v_1}c_{v_2}\in\{\pm1\}^3/\pm1$ (coordinatewise product), which takes four
values. The Gram matrices are as follows.
\begin{center}
\renewcommand{\arraystretch}{2.3}
\begin{tabular}{lll}
\toprule
$d$ & Gram matrix of $(P_{-1},P_0,P_1)$ & type\\
\midrule
$(+,+,+)$ & $\left(\begin{smallmatrix}2&-1&-1\\-1&2&-1\\-1&-1&2\end{smallmatrix}\right)$ & $A_2$; $P_{-1}+P_0+P_1=O$ (collinear)\\
$(-,+,+)$ & $\left(\begin{smallmatrix}2&0&0\\0&2&-1\\0&-1&2\end{smallmatrix}\right)$ & $A_1\oplus A_2$, end term orthogonal\\
$(+,+,-)$ & $\left(\begin{smallmatrix}2&-1&0\\-1&2&0\\0&0&2\end{smallmatrix}\right)$ & $A_2\oplus A_1$, end term orthogonal\\
$(+,-,+)$ & $\left(\begin{smallmatrix}2&0&-1\\0&2&0\\-1&0&2\end{smallmatrix}\right)$ & $A_2\oplus A_1$, middle term orthogonal\\
\bottomrule
\end{tabular}
\end{center}
If $b$ has a double zero, the Gram matrix is of type $A_2$ and the three points are collinear.
\item \emph{Realisation.} All five cases occur with all fibres $\mathrm I_1$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Use the flips to make $c_{v_1}=(+,+,+)$. Then $c_{v_2}=d$, and $d$ is defined up to the global
sign at $v_2$. Theorem~\ref{thm:ff} gives $\langle P_i,P_j\rangle=-\tfrac12\bigl(1+d(i)d(j)\bigr)$ for
$i\ne j$, which produces the four matrices.

For a double zero, $\langle P_i,P_j\rangle=-c(i)c(j)$. After flips the Gram matrix is $A_2$, which has
rank $2$ with kernel $(1,1,1)$. So $P_{-1}+P_0+P_1$ has height $0$. The Mordell--Weil group of a rational
elliptic surface with irreducible fibres is torsion-free: it is the $E_8$ lattice
\cite[Ch.~8]{SchuettShioda}. So
$P_{-1}+P_0+P_1=O$. In the $d=(+,+,+)$ case the same argument applies.

(b) Lemma~\ref{lem:interp} reduces realisation to linear algebra. One explicit member of each family
with $\Delta$ squarefree of degree $12$ is listed in Appendix~\ref{app:comp}, item~A.9. In each one,
$y_0(v)\ne0$ at the zeros of $b$, and the Gram matrix was recomputed independently of
Theorem~\ref{thm:ff}, from intersection numbers. For example, for $d=(+,-,+)$ take
\[
a=2t^2+2t+3,\quad b=t^2-t,\quad
\begin{cases}
y_{-1}=-16t^3+35t^2-15t+2,\\
y_0=-t^3+t^2-8t+2,\\
y_1=2t^3+3t^2-t+2,
\end{cases}
\]
with $f$ given by Lemma~\ref{lem:interp}. For the double zero, take a collinear triple on the line
$y=mx+k$ and put $f=(mx+k)^2+\prod_i(x-x_i)$ with $b=t^2$.
\end{proof}

\begin{theorem}[Sign data on elliptic $K3$ surfaces]\label{thm:k3}
Let $\chi=2$, let $b$ have four simple zeros, and assume all fibres are $\mathrm I_1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Normalise $c_{v_1}=(+,+,+)$. The sign data at the other three zeros then form one of $20$
multisets of classes. All $20$ are realised, so every equivalence class of sign data occurs. Their Gram
matrices, given by Theorem~\ref{thm:ff}, agree with direct intersection counts.
\item The old Gram matrix
$\left(\begin{smallmatrix}4&-1&1\\-1&4&0\\1&0&4\end{smallmatrix}\right)$, with a cosine $+\tfrac14$,
is realised by the sign data
\[\bigl((+,+,+),\,(-,+,+),\,(+,+,-),\,(+,+,-)\bigr).\]
\item Sign data with $c_v(-1)c_v(1)$ constant across the four zeros are realised as well. They give
$\langle P_{-1},P_1\rangle=\pm2$, that is, a cosine $\pm\tfrac12$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Each of the other three zeros carries one of four classes, and the zeros are unordered, which
gives $\binom{6}{3}=20$ multisets. This overcounts equivalence classes, because the choice of reference
zero is not fixed, but it covers all of them. For realisation, see item~A.9 of the
appendix.
\begin{itemize}
\item For each class, Lemma~\ref{lem:interp} yields a linear family, from which a member was drawn.
\item Each member has $\Delta$ squarefree of degree $24$, and $y_0(v)\ne0$ at all four zeros.
\item In each case the Gram matrix was computed from intersection numbers, and it equals the formula.
\end{itemize}
(b) is one of the $20$ cases. Explicitly, $b=t(t-1)(t+1)(t-2)$ and $a=-3t^3+2t^2+t-3$, with
\begin{align*}
y_{-1}&=\tfrac{13}2t^6-20t^5+51t^4-38t^3-\tfrac{101}2t^2+63t-3,\\
y_0&=t^6-2t^5+35t^4-32t^3-38t^2+30t-3,\\
y_1&=-3t^6-t^5+2t^4-t^3-3t-3,
\end{align*}
and $f$ is given by Lemma~\ref{lem:interp}.

(c) These are the cases $c_{v_k}\in\{(+,+,+),(+,-,+)\}$ for $k=2,3,4$, and all of them are realised.
\end{proof}

\begin{remark}[Signs and obtuseness]\label{rem:k3}
A positive cosine is not an invariant of a progression: replacing $P_i$ by $-P_i$ keeps the
$x$-progression and changes signs in the Gram matrix. The invariant quantity is
$\Pi=G_{-1,0}\,G_{0,1}\,G_{-1,1}$. When $\Pi\le0$, such flips make every off-diagonal entry $\le0$, so
the triple is obtuse up to sign. For four simple zeros, $\Pi\le0$ always holds. To see this, write $u_v=c_v(-1)c_v(0)$ and
$w_v=c_v(0)c_v(1)$. Then $\Pi=-\tfrac18S_uS_wS_{uw}$, where $S_u=\sum_vu_v$. If $S_u$ and $S_w$ are both
nonzero, each of $u$ and $w$ has at most one entry differing from the majority, and a check of the
cases gives $S_uS_wS_{uw}\ge0$. For example, the matrix in~(b) becomes
$\left(\begin{smallmatrix}4&-1&-1\\-1&4&0\\-1&0&4\end{smallmatrix}\right)$ after flipping $P_1$.
\end{remark}

\section{Relation to earlier work}\label{sec:prior}

The analytic ingredients of Section~\ref{sec:kernels} are not new. What appears to be new is how they
are combined.
\begin{itemize}
\item \textbf{Positive-type Néron functions.} Baker and Petsche \cite[Prop.~2, (13)]{BP} prove that the
archimedean Néron function has nonnegative Fourier coefficients
$\widehat\lambda(\gamma_\omega)=b/(2\pi|\omega'|^2)$; compare Lemma~\ref{lem:green}. They smooth it by
convolution with a heat kernel, where we use a disc measure (Lemma~\ref{lem:smooth}). For
multiplicative reduction they use the Fourier positivity of the Bernoulli term
\cite[Prop.~5]{BP}. Their Theorem~8 sums local discrepancies into a global lower bound for
$\sum_{i\ne j}\hh(P_i-P_j)$.
\item \textbf{Fourier positivity at bad places.} Hindry and Silverman \cite[\S3, \S4]{HS} use the
positivity of $\widehat{B_2}$, through the Blanksby--Montgomery--Fejér argument, to bound weighted sums
of local heights at places of multiplicative reduction. To handle additive reduction they pass to
multiples of the point.
\item \textbf{Average Green-function bounds.} Faltings and Elkies bound the average of the
Arakelov--Green function over pairs of $n$ points from below by $-O((\log n)/n)$. Wilms
\cite{Wilms} gives an alternative, effective proof. This is the Riemann-surface analogue of
Baker--Petsche's archimedean discrepancy, and like it, it controls the quadratic form at the all-ones
vector only.
\item \textbf{Gram matrices and lattice symmetry.} Prakash \cite{Prakash} bounds Néron--Tate heights by
spectral-gap criteria for automorphisms acting on the Mordell--Weil lattice. That work uses the height
Gram matrix, but for a different purpose: effective Mordell rather than progressions.
\item \textbf{Quasi-orthogonality.} Helfgott and Venkatesh \cite[\S3]{HV} prove that integral points
are nearly orthogonal in the Mordell--Weil lattice, using local heights and a Mumford-type gap
principle.
\end{itemize}

What the present argument adds:
\begin{enumerate}[label=(\alph*)]
\item \emph{Antisymmetrisation} (Lemma~\ref{lem:posdef}). The kernel $F(g_i-g_j)-F(g_i+g_j)$ is
insensitive to real characters, and it yields a matrix inequality
$G\preceq\tfrac14\diag(B_i)$ valid for every test vector. Baker--Petsche's kernel
$\lambda(P_i-P_j)$ controls only the quadratic form at the all-ones vector, i.e.\
$\mathbf 1^TG\mathbf 1-\tr G$, and positivity of the full Fourier series is needed there.
\item \emph{Additive reduction without base change.} Positivity at characters of order $>2$ holds for
every Kodaira type (Proposition~\ref{prop:cp}), and the component terms cancel from the diagonal
(Theorem~\ref{thm:exact}). Baker--Petsche work over a field where $E$ is semistable; Hindry--Silverman
replace $P$ by a multiple.
\item \emph{The exact diagonal identity}~\eqref{eq:exact}, together with its application to
progressions via the local theory of Sections~\ref{sec:local}--\ref{sec:denominator}.
\end{enumerate}
We have not found (a) or (c) in the literature checked
(\cite{BP,Pet,HS,HV,CPS,Sil90,Wilms,Prakash}). A wider search of matrix forms of the Mumford gap
principle is still advisable before claiming novelty.

\section{Comparison with the exponential bounds}\label{sec:GFP}

Several results bound progression length exponentially in the rank:
\begin{itemize}
\item Garcia-Fritz and Pasten \cite{GFP19}: $1+r\ge c(j_0)\log\max\{\beta_x,\beta_y\}$ for curves with
fixed $j$-invariant, with $c(j_0)\asymp1/\log\log H(j_0)$.
\item Combined with Gao--Ge--Kühne \cite{GGK}, their method gives the uniform bound $n\le c(d)^{1+\rank\Gamma}$
\cite[Thm.~1.1]{GFP26b}.
\item Harrison, Mudgal and Schmidt \cite{HMS} prove $|A|\le C^{1+r}$ with an effective absolute $C$.
\item \cite{GFP26a} deduces uniform boundedness of progression lengths from uniform boundedness of
ranks, via Dimitrov--Gao--Habegger \cite{DGH}.
\end{itemize}
Corollary~\ref{cor:general} concerns integral progressions only. It is linear in the span rank, but has
a $\sqrt{\log H_f}$ dependence on the model. The two kinds of result are complementary, and the useful
bound is the minimum of the two.

\begin{center}
\small
\begin{tabular}{p{3.4cm}p{4.6cm}p{6.2cm}}
\toprule
result & statement & effect of Corollaries~\ref{cor:general} and~\ref{cor:families}\\
\midrule
\cite[Thm.~1.1]{GFP19} & $1+r\ge c(j_0)\log\beta$ & $s\ge(\tfrac23-\varepsilon)N-O_\varepsilon(\sqrt{1+\log H_f})$: linear, and about the span itself (Bremner's ``tend to be independent'')\\
\cite[Cor.~1.3]{GFP19} (twists) & $\beta(E^{(D)})\le C(E)^{\omega(D)+1}$ & $\beta_{\rm int}(E^{(D)})\ll_E\omega(D)+\sqrt{\log|D|}$\\
\cite[Cors.~1.4, 1.5]{GFP19} & bounded ranks $\Rightarrow$ bounded $\beta$; Mohanty & not improved: the $\sqrt{\log H_f}$ term blocks uniformity; unconditionally $\beta_{\rm int}(y^2=x^3+n)\le(\tfrac32+\varepsilon)r+O(\sqrt{\log|n|})$\\
\cite[Thms.~1.6, 1.7]{GFP19} & bounded average moments & moments not improved (the average of $(\log n)^{k/2}$ grows). Using the bounded averages of $\kappa^{r}$ ($\kappa>1$) that \cite{GFP19} uses, for $B\gg\sqrt{\log x}$ the tail $\Pr(\beta_{\rm int}>B)$ decays exponentially in $B$; the bound $\beta\le e^{O(1+r)}$ gives only polynomial decay\\
\cite[Thm.~1.2]{GFP19} (torsion) & no long progressions of torsion & not touched\\
\bottomrule
\end{tabular}
\end{center}

\section{Open problems}\label{sec:status}

\begin{enumerate}
\item Remove the $\sqrt{\log H_f}$ term in Theorem~\ref{thm:main}, for instance via a Lang-type lower
bound for $\hh$ on progression points. This would make the bound uniform in $E$.
\item Extend the spectral cap to rational points with mixed denominators. The exact
identity~\eqref{eq:exact} holds for arbitrary points; what changes is the level bound of Step~2 of
Theorem~\ref{thm:cap}.
\item Treat quartic models, such as MacLeod's $14$-term examples \cite{MacL}. The local theory
applies, but the spectral half needs the local heights of the Jacobian.
\item Does a $7$-term $x$-progression with no collinear triple have a smooth zero at a good prime?
\item Extend Theorem~\ref{thm:types} to $N\ge4$ terms on rational elliptic surfaces. For $N=6$,
Corollary~\ref{cor:ff} forces $c_1\perp c_2$.
\item Determine whether the antisymmetrised kernel of Lemma~\ref{lem:posdef} appears in matrix forms
of the Mumford gap principle; see Section~\ref{sec:prior}.
\end{enumerate}

\appendix
\section{Computations}\label{app:comp}

All computations were run with PARI/GP~2.17.2 (through \texttt{cypari2}) and SymPy.
\begin{enumerate}[label=A.\arabic*,leftmargin=*]
\item \emph{Identities.} The sum and product formulae for $x(P\pm Q)$ in Step~2 of
Theorem~\ref{thm:cap}, and the duplication numerator in Step~3, were verified symbolically for
$y^2=x^3+a_2x^2+a_4x+a_6$.
\item \emph{Fourier coefficients.} $\widehat c(k)=1/(4m\sin^2(\pi k/m))$ for type $\mathrm I_m$ was
checked to $10^{-9}$ for all $m<200$ and all $k$.
\item \emph{Archimedean constants.} $j(i\sqrt3/2)=2309.5777\ldots$, so the tail in Step~3 of
Proposition~\ref{prop:arch} is $1334.8$. The factor $|\prod(1-q^n)|^{24}$ was at least $0.957$ on
$2000$ random $\tau$. A random search over $\tau$ and $z$ gave an empirical value
$0.62<c_0=1.68$ for Step~1.
\item \emph{Forbidden range.} Tables~\ref{tab:forbidden} and~\ref{tab:ratio} were computed by
evaluating~\eqref{eq:shift} exactly, for every $H$, using the monotonicity in $p$. They agree with the
earlier figures ($293$, $2819$, $19213$). A sampled check gives $\max(N_{\max}(p)-7\sqrt p)\approx30$,
well inside the proved $77$.
\item \emph{Spectral cap.} As in Remark~\ref{rem:capcheck}. The levels were computed on
\texttt{ellminimalmodel}, the distances via \texttt{ellpointtoz} with a search over nearby lattice
points, and $G$ from $\tfrac12$\texttt{ellheight}. No violation occurred.
\item \emph{Nine $8$-term solutions.} Proposition~\ref{prop:nine}. Damped primes were detected by the
vanishing of both partial derivatives at the reduction, in the minimal model; types came from
\texttt{elllocalred}.
\item \emph{Smooth zeros.} Proposition~\ref{prop:smooth}.
\begin{itemize}
\item Length $7$: \texttt{ellrank} returns $[7,7]$; $7$ has type $\mathrm I_0$; $19$ and $43$ have
type IV.
\item Length $8$: from $146G$, on a model minimal at $7$ (from \texttt{elllocalred}): good reduction,
$v_7(b)=1$, and $Y\bmod7\in\{\pm1\}$.
\end{itemize}
\item \emph{Function-field example.} The section identities and the discriminant of
Example~\ref{ex:A2A1} were checked symbolically.
\item \emph{Realising sign data} (Theorems~\ref{thm:types} and~\ref{thm:k3}). For $\chi=1$ we took
$b=t(t-1)$, and for $\chi=2$ we took $b=t(t-1)(t+1)(t-2)$. For each class of sign data:
\begin{itemize}
\item we solved the linear conditions of Lemma~\ref{lem:interp} and drew a random small integer member
together with a random $a$;
\item we checked $y_i^2=f(x_i)$ and $\deg A_k\le k\chi$;
\item we checked that $\Delta$ is squarefree of degree $12\chi$ and that $y_0(v)\ne0$ at every zero
of $b$;
\item we computed $P_i\cdot P_j$ as $\deg\gcd(x_i-x_j,y_i-y_j)$ plus the same quantity at
$t=\infty$, in the chart $(s^{2\chi}x,s^{3\chi}y)$, and recovered the Gram matrix from
$\langle P_i,P_j\rangle=\chi-P_i\cdot P_j$.
\end{itemize}
All $4$ classes for $\chi=1$ with simple zeros, the collinear double-zero case, and all $20$
multisets for $\chi=2$ were realised. In every case the intersection-count Gram matrix equals the
formula of Theorem~\ref{thm:ff}. The scripts are available from the author on request.
\end{enumerate}

\section*{Use of AI tools}
This paper is the result of human-directed work with Claude (Anthropic), accessed through a Claude Pro
subscription. Over many conversations, the author directed the research, and synthesized and assembled
the results with Claude's assistance. Claude contributed substantially to developing the proofs, to
running the computations reported in Appendix~\ref{app:comp}, and to drafting the text. The author
takes responsibility for the content of the paper.

\end{document}